\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,margin=1.13in,headheight=14pt]{geometry}
\usepackage{lmodern,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{154B62}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Johnny Paglino},pdftitle={Recovering a generic positive three-form on R7 from its 21 critical heights},pdfsubject={53C38, 15A69, 14N10}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{calculation}[theorem]{Calculation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}\newcommand{\CC}{\mathbb C}\newcommand{\ZZ}{\mathbb Z}\newcommand{\QQ}{\mathbb Q}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title[Recovering a positive three-form]{Recovering a generic positive three-form on $\RR^7$\\ from its 21 critical heights}
\author{Johnny Paglino}
\urladdr{https://github.com/paglijoh-code}
\date{January 2027}
\begin{document}
\begin{abstract}
A three-form on Euclidean $\RR^7$ defines a height function on oriented three-planes. For a general form there are exactly $21$ complex planes where the squared height is stationary and not zero. We consider positive forms, the real forms equivalent to the octonion form under $\GL(7,\RR)$. We show that for a generic positive form the unordered list of these $21$ squared heights, including those at complex planes, is shared by exactly sixteen classes of positive forms under $O(7)$. The sixteen classes are the common level set of fourteen explicit polynomials. So the heights determine the form up to a rotation or reflection and a choice among sixteen. In particular the list determines the singular values of the linear map that relates the form to the octonion form. The proof uses several exact computer calculations over the rationals and modulo primes.
\end{abstract}
\maketitle
\section{Introduction}

A three-form $\omega$ on Euclidean $\RR^7$ assigns a number to each oriented three-plane $W$, its \emph{height} $\omega(p_1,p_2,p_3)$ for an oriented orthonormal basis of $W$. Some planes are critical for this function. Suppose we are told the heights of all critical planes, but not which planes they belong to. Can we find the form? We can at best find it up to a rotation. We show that for a large open class of forms the list determines a polynomial description of the form, and that this leaves exactly sixteen possibilities.

Let $C$ be the three-form of the octonions, $C(x,y,z)=\ip{x\times y}{z}$, in the basis fixed in Section~\ref{sec:setup}. A form is \emph{positive} if it is $A^*C$ for some $A\in\GL(7,\RR)$. Positive forms make up an open subset of the $35$-dimensional space $\Lambda^3(\RR^7)^*$. The metric is fixed throughout, so a positive form is in general not adapted to it. Two forms are \emph{equivalent} if one is taken to the other by an element of $O(7)$. In particular $\omega$ and $-\omega$ are equivalent, but $\omega$ and $2\omega$ are not. Classes of positive forms have $35-21=14$ parameters.

Extend $\omega$ and the metric to $\CC^7$ as complex \emph{multilinear} forms. For a complex three-plane $W$ with basis $w_1,w_2,w_3$ and nondegenerate metric, put
\begin{equation}\label{lam}
 \lambda_\omega(W)=\frac{\omega(w_1,w_2,w_3)^2}{\det(\ip{w_i}{w_j})}.
\end{equation}
For a real plane this is the square of the height. For general $\omega$ the function $\lambda_\omega$ has exactly $21$ critical planes with $\lambda_\omega\neq0$ \cite{P}. We call the unordered list of these $21$ values, with multiplicity, the \emph{squared strengths} of $\omega$. It is the same thing as the polynomial $\prod_{i=1}^{21}(x-\lambda_i)$, whose coefficients are real for real $\omega$.

\begin{theorem}\label{main}
There is a nonzero real polynomial $\Theta$ on $\Lambda^3(\RR^7)^*$ such that the following holds for each positive form $\omega$ with $\Theta(\omega)\neq0$. It has $21$ simple critical planes with distinct nonzero squared strengths. Among the positive forms with $21$ simple critical planes, those with the same $21$ squared strengths as $\omega$ form exactly sixteen equivalence classes, including the class of $\omega$.
\end{theorem}

Three points in this statement matter. First, the list includes the values at critical planes that are not real. The real ones alone can be fewer. Section~\ref{sec:control} gives an open set of positive forms for which all $21$ are real and another for which only $19$ are. Secondly, only positive forms are compared. We say nothing about the number of complex forms, or of other real forms, with the same list. Thirdly, $\Theta$ is not explicit. For special forms the number of classes can be different. For $C$ itself the critical planes are not isolated.

The sixteen classes are described as follows. Each positive form is equivalent to $(M^{-1/2})^*C$ for a positive definite symmetric matrix $M$, unique up to the action of $G_2$. In Section~\ref{sec:setup} we define a list $F(M)$ of fourteen polynomials in $M$, invariant under $G_2$: the traces of the powers of $M$, six mixed traces $\operatorname{tr}(D^iK(D))$, where $D$ is the traceless part of $M$ and $K$ a quadratic expression in it, and one more polynomial of degree $9$.

\begin{theorem}\label{main2}
Let $\omega_M$ and $\omega_{M'}$ be positive forms, where $\Theta(\omega_M)\ne0$ and $\omega_{M'}$ has $21$ simple critical planes. Then the squared strengths of $\omega_M$ and $\omega_{M'}$ agree if and only if $F(M)=F(M')$.
\end{theorem}

So the strengths determine the eigenvalues of $M$, which are the squares of the singular values of $A^{-1}$ when $\omega=A^*C$. What they leave open is a choice among sixteen positions of the eigenvectors relative to the octonion product. The number arises as $2^7/2^3$. Near a suitable diagonal matrix, $F$ is in good coordinates $(b,u)\mapsto(b,u_1^2,\dots,u_7^2)$, and eight of the $2^7$ sign choices for $u$ are realized by symmetries of the product.

\subsection*{Outline of the proof}
Let $z_i=1/\lambda_i$, and let $N_j$ be the $j$-th elementary symmetric function of the $z_i$ multiplied by the discriminant of $M$.

\emph{Equal $F$ implies equal strengths.} We show that the $N_j$ are polynomials in $M$ (Section~\ref{sec:den}). The moments of $\omega_M(W)^2$ over all real planes are determined by $F(M)$ (Section~\ref{sec:moments}). They determine all $21$ critical values (Section~\ref{sec:period}). Since $F$ contracts no hypersurface (Section~\ref{sec:descent}), it follows that the $N_j$ are polynomials in $F$ (Section~\ref{sec:common}).

\emph{Equal strengths imply equal $F$.} The polynomial of strengths and $F$ have locally the same information outside codimension two. But a second form with the same strengths could be far away. We study where $F$ is critical (Section~\ref{sec:angular}), and show that the strengths recognize infinitesimally the motions of $M$ that keep the differences of its eigenvalues (Section~\ref{sec:tangent}). In a neighborhood of one explicit matrix we find all competitors directly (Section~\ref{sec:control}). Finally we carry the number of competitors to all general forms (Section~\ref{sec:transport}). Here we have to exclude that competitors disappear or arise. They stay in a compact set, and the recognition of motions with fixed gaps prevents their eigenvalues from colliding.

Parts of the proof are exact computer calculations with integers or modulo primes. They are stated as Calculations, each with what is computed, and listed in Section~\ref{sec:calc}. They use no floating-point arithmetic.

\subsection*{Relation to earlier work}
The forward part of the problem is well studied. The equation for critical planes and its meaning as closure under a product are in Harvey and Lawson \cite[Appendix~A]{HL} and Robles \cite{R}. The closed planes and the largest and smallest height of a positive form occur in Rochdi's thesis \cite[\S3.1]{Ro} in the language of division algebras. The description of classes by symmetric matrices up to $G_2$ is in Darpö \cite{Da}. The number $21$ was computed in \cite{P} from the formula of Aluffi and Harris \cite[Theorem~8.1]{AH}. It is an example of a Euclidean distance degree \cite{DHOST}.

The polynomial with roots $\lambda_i$ is, up to normalization, an instance of the distance polynomials of Ottaviani and Sodomaco \cite{OS}. In their setting the $\lambda_i$ are roots of the distance polynomial of the variety dual to the cone over $\Gr(3,7)$ at the point $\omega$, by their duality theorem \cite[Theorem~3.2]{OS}. For matrices \cite[Theorem~8.1]{OS} the distance polynomial gives the singular values and so determines the matrix up to orthogonal changes of both bases. They recover the variety from its distance function. The question here is to recover the point from the polynomial.

Inverse questions of this kind have been studied for symmetric tensors. Galuppi, Gesmundo, Turatti and Venturello \cite{GGTV} show finiteness of the fibers of the characteristic polynomial in some cases and conjecture it in general, for a notion of eigenvalue without a metric. Two inequivalent real cubics with the same $Z$-eigenvalues are in \cite{FHRY}. Turatti \cite{Tu} shows that a general tensor is determined up to scale by its singular vector tuples, if its format satisfies a triangle inequality and some degree is odd. There the vectors and not the values are given. Critical points of alternating tensors on Grassmannians are studied for random tensors in \cite{DR,DLST}. In physics, $\omega$ is a real state of three fermions with seven orbitals and the largest $\lambda$ measures its overlap with the closest Slater determinant; see \cite{PZD} and its references.

We have not found Theorem~\ref{main} or another statement that recovers a positive three-form from its critical heights in the literature we examined. Some possibly relevant sources were not accessible to us. These are \"Unal's note \cite{Un} and Zhou's article \cite{Zh} on critical values of calibrations, known to us only through an abstract or descriptions by others, and the article \cite{CM} on quadratic division algebras, which we know only through citations.

\section{Forms, metrics and measurements}\label{sec:setup}

\subsection*{The octonion product}
Let $V=\RR^7$ with its Euclidean metric and let
\[
 C=e^{123}+e^{145}+e^{246}+e^{347}+e^{176}+e^{257}+e^{365} .
\]
The product $\ip{x\times y}{z}=C(x,y,z)$ is that of the imaginary octonions. We use
\begin{equation}\label{oct}
 x\times(x\times y)=-\ip xx y+\ip xy x ,\qquad
 \ip{x\times y}{x\times y}=\ip xx\ip yy-\ip xy^2 ,
\end{equation}
which hold for $x,y\in V_\CC=V\otimes\CC$ with the complex \emph{bilinear} extension of the metric. A vector is \emph{null} if $\ip xx=0$, and a subspace is \emph{isotropic} if the metric vanishes on it. The stabilizer of $C$ in $\GL(7,\RR)$ is the group $G_2\subset SO(7)$, of dimension $14$.

\begin{lemma}\label{null}
Let $n\in V_\CC$ be null and nonzero. Then $L_n=\ker(n\times\cdot)$ is an isotropic three-space containing $n$, and $x\times y\in\CC n$ for $x,y\in L_n$, not always zero. If $a\times b=0$ for independent $a,b$ then $a,b$ span an isotropic plane. No three-space $W\subset V_\CC$ has $x\times y=0$ for all $x,y\in W$.
\end{lemma}
\begin{proof}
If $a\times b=0$ then \eqref{oct} gives $\ip aa b=\ip ab a$, so $\ip aa=\ip ab=0$, and likewise $\ip bb=0$. This is the second assertion. It also shows that $L_n$ is isotropic: for $x\in L_n$ independent of $n$ it gives $\ip xx=\ip xn=0$, and then polarize. The group $G_2^\CC$ acts transitively on null lines, because two orthonormal vectors can be completed to an octonion frame and every null line is spanned by some $a+\mathrm i b$ with $a,b$ orthonormal. The space $L_n$ depends only on the line of $n$. For $n=e_1+\mathrm i e_2$ one finds that $L_n$ is spanned by $n$, $e_4-\mathrm i e_7$ and $e_5+\mathrm i e_6$, and that $(e_4-\mathrm i e_7)\times(e_5+\mathrm i e_6)=2n$. A three-space with zero product would equal $L_n$ for each of its nonzero vectors $n$, a contradiction.
\end{proof}

\subsection*{Positive forms}
A form $\omega\in\Lambda^3V^*$ is \emph{positive} if $\omega=A^*C$ with $A\in\GL(7,\RR)$; both orientations are allowed. Two forms are \emph{equivalent} if they differ by an element of $O(7)$. We keep the overall scale. Writing $A=SR$ with $S$ symmetric positive definite and $R$ orthogonal, each class contains a form
\begin{equation}\label{model}
 \omega_M=(M^{-1/2})^*C,\qquad M\text{ symmetric positive definite.}
\end{equation}
The forms $\omega_M$ and $\omega_{M'}$ are equivalent exactly when $M'=gMg^t$ with $g\in G_2$. Indeed, suppose $(M'^{-1/2})^*C=(M^{-1/2}R)^*C$ with $R\in O(7)$. Then $g=M'^{-1/2}R^{-1}M^{1/2}$ preserves $C$, so it is orthogonal, and $M'^{-1/2}=gM^{-1/2}R$ gives $M'^{-1}=gM^{-1}g^t$. The converse is the same computation. We call $M$ the \emph{inverse metric}.

Suppose $M$ has simple spectrum. Order its eigenvalues and choose unit eigenvectors $u_1,\dots,u_7$ with positive orientation. The class is then given by the eigenvalues and by the table $C_{ijk}=C(u_i,u_j,u_k)$, which runs over $SO(7)/G_2\cong\mathbb{RP}^7$. Write the eigenvalues as $m+d_i$ with $\sum d_i=0$. We therefore use the connected $14$-dimensional manifold
\begin{equation}\label{source}
 \mathcal X=\{(d,m,s):\ d_1<\dots<d_7,\ \textstyle\sum d_i=0,\ m>-d_1,\ s\in\mathbb{RP}^7\}.
\end{equation}
The list $d$ is the \emph{centered spectrum}. Changing signs of an even number of $u_i$ gives an action of a group of order $64$ on $\mathcal X$ whose orbits are the equivalence classes with simple spectrum. The action is free at a general point: when all $C_{ijk}$ with distinct indices are nonzero, a sign change fixing the table has $\epsilon_i\epsilon_j\epsilon_k=1$ for all triples, so all $\epsilon_i$ agree, and $\epsilon_i^3=1$.

A table whose nonzero entries are $\pm1$ on seven triples of axes is a \emph{Fano table}, and the triples are its \emph{lines}. In the formula for $C$ above, the labels $1,\dots,7$ are written so that the lines are the triples with $i\oplus j\oplus k=0$, where $\oplus$ is addition of binary digits. Each pair of axes $i,j$ lies on one line, with third axis $i\oplus j$. The rotations $R(x)y=x\times y$ satisfy $\mathfrak{so}(7)=\mathfrak g_2\oplus R(V)$. At a Fano table, infinitesimal rotation in the plane of axes $i,j$ changes only table entries whose index sum is $i\oplus j$, and changes some of them. Hence seven rotations with seven different sums are independent modulo $\mathfrak g_2$.

\subsection*{Strengths}
Let $X$ be a $7\times3$ matrix whose columns $x_1,x_2,x_3$ span a three-plane $W$. Put
\begin{equation}\label{zdef}
 c=C(x_1,x_2,x_3),\quad G=X^tMX,\quad \lambda=\frac{c^2}{\det G},\quad z=\frac1\lambda=\frac{\det G}{c^2}.
\end{equation}
These are unchanged by a change of basis. If $Y=M^{1/2}X$ then $\lambda=\omega_M(Y)^2/\det(Y^tY)$ is the square of the height of the plane spanned by $Y$. Let
\[
 A=A(X)=(x_2\times x_3,\ x_3\times x_1,\ x_1\times x_2),\qquad X^tA=c\,I .
\]
At a plane with $c\det G\ne0$ the function $\lambda$ is stationary if and only if
\begin{equation}\label{stat}
 MX=A R,\qquad R=G/c .
\end{equation}
Indeed, stationarity says that the columns of $A$ annihilate the $M$-orthogonal complement of $W$, so $A=MXS$ for some $S$, and $X^tA=cI$ gives $GS=cI$. Such planes are the \emph{critical planes}, and the numbers $\lambda$ on them are the \emph{squared strengths}. From \eqref{stat}, $z=c\det R$, and since the plane is stationary the derivative of $z$ in a symmetric direction $H$ along a simple critical plane is
\begin{equation}\label{dz}
 d_Hz=z\,\operatorname{tr}(XG^{-1}X^tH).
\end{equation}

\begin{theorem}[{\cite[Theorem 1.4]{P}}]\label{count}
For $\omega$ in a nonempty Zariski open subset of $\Lambda^3V_\CC^*$ there are exactly $21$ critical planes in $\Gr(3,V_\CC)$ on which the metric is nondegenerate. If a form has $21$ simple critical planes of this kind, it has no others.
\end{theorem}

Both statements are proved in \cite{P}. The number comes from an Euler characteristic. For the second statement, the pairs of a form and a solution form a vector bundle over the planes and are irreducible. So a form with $21$ simple solutions and a further one would be a limit of general forms with at least $22$ solutions.

The planes counted are the solutions of the closure equations of \cite{P}, twelve equations in the twelve coordinates of the plane, and a plane is \emph{simple} if their derivative in these coordinates is invertible there. We add that for $\omega$ in a nonempty Zariski open set all $21$ planes are simple. For each plane with nondegenerate metric the closure equations are twelve independent linear conditions on $\omega$. So the pairs $(W,\omega)$ that satisfy them form a vector bundle over an open subset of $\Gr(3,V_\CC)$. It is a smooth irreducible variety $\mathcal W$ of dimension $12+35-12=35$. The projection $\mathcal W\to\Lambda^3V_\CC^*$ is dominant, because a general fiber has $21$ points. By generic smoothness its differential is bijective at all points over a nonempty Zariski open set of forms. The kernel of this differential at $(W,\omega)$ consists of the tangent vectors $(\dot W,0)$ for which $\dot W$ is annihilated by the derivative of the closure equations. So this derivative is injective, hence invertible, and $W$ is simple.

A plane where the height vanishes may also satisfy the closure equations. This does not happen for general forms. We say that $\omega$ is \emph{general} when it has $21$ simple critical planes with distinct finite nonzero values $\lambda_1,\dots,\lambda_{21}$. General forms are dense, for the following reasons. The condition $c=0$ is a further independent linear condition on $\omega$, so it defines a proper closed subset of $\mathcal W$. At a simple critical plane with unit Plücker vector $p$ the derivative of $\lambda$ in the direction $\eta$ is $2\omega(p)\eta(p)$; distinct planes have independent $p$, so two values do not agree identically. The $21$ critical planes are permuted transitively by monodromy, because $\mathcal W$ is irreducible.

Since $\Lambda^3V_\CC^*$ has an open $\GL(7,\CC)$-orbit containing the positive forms, and these are an open set of real forms, the same is true for $\omega_M$ with $M$ general. Denote by
\[
 e_j=e_j(z_1,\dots,z_{21}),\qquad 0\le j\le21,
\]
the elementary symmetric functions of the reciprocals. They are rational functions of $M$, homogeneous of degree $3j$ by \eqref{zdef}.

\subsection*{The measurements}
For symmetric $M$ let
\[
 K(M)_{ij}=\tfrac12\sum_{a,b,c,d}C_{iab}C_{jcd}M_{ac}M_{bd},\qquad
 T(M)_{ij}=\sum_{a,b,c,d}C_{iab}C_{jcd}M_{ac}(M^2)_{bd}.
\]
In an eigenframe, $K_{ij}=\sum_{a<b}m_am_bC_{iab}C_{jab}$. Put
\begin{equation}\label{PQH}
 P_i=\operatorname{tr}M^i,\quad Q_i=\operatorname{tr}(M^iK),\quad
 H=-[x^2]\det(M+xK)-3\operatorname{tr}(\operatorname{adj}(M)\,T),
\end{equation}
where $[x^2]$ takes the coefficient. These have degrees $i$, $i+2$ and $9$. With $M=mI+D$, $\operatorname{tr}D=0$, the \emph{measurements} are
\begin{equation}\label{F}
 F(M)=\bigl(\operatorname{tr}M;\ P_2(D),\dots,P_7(D);\ Q_1(D),\dots,Q_6(D);\ H(D)\bigr)\in\CC^{14}.
\end{equation}
Their degrees are $1;2,\dots,7;3,\dots,8;9$, with sum $70$. They are invariant under $G_2$, so $F$ is a map on $\mathcal X$ invariant under the sign changes.

\section{The reciprocal polynomial and its denominator}\label{sec:den}

Write $\operatorname{disc}M$ for the discriminant of the characteristic polynomial of $M$, of degree $42$, and
\begin{equation}\label{N}
 N_j=\operatorname{disc}(M)\,e_j(z_1,\dots,z_{21}),\qquad 0\le j\le21 .
\end{equation}

\begin{proposition}\label{den}
Each $N_j$ is a polynomial in the entries of $M$, homogeneous of degree $42+3j$. If $M_0$ is an invertible complex symmetric matrix with simple spectrum, then the critical values $z$ of general matrices $M$ near $M_0$ stay bounded.
\end{proposition}

The proof looks at how $z$ can tend to infinity. Put $S=\kappa\operatorname{adj}G$ with $\kappa=c/\det G$. At a critical plane \eqref{stat} reads
\begin{equation}\label{statS}
 A=MXS,\qquad GS=cI,\qquad \det S=c/z,\qquad \operatorname{adj}S=G/z,\qquad 1/z=\kappa c .
\end{equation}

\begin{lemma}\label{contact}
Let $M\to M_0$ with $\det M_0\ne0$, and suppose critical planes $W$ with $z\to\infty$ converge to $W_0$. Then $W_0=L_n$ for a null eigenvector $n$ of $M_0$. In particular $\operatorname{disc}M_0=0$. If the $M_0$-Gram matrix of $L_n$ has rank two, then $\kappa$ has a finite nonzero limit.
\end{lemma}
\begin{proof}
Choose bases $X\to X_0$. Since $M_0X_0$ is injective and $A$ is bounded, $S$ is bounded, and we may pass to a limit $S_0$, a symmetric matrix. As $G$ is bounded, \eqref{statS} gives $\operatorname{adj}S_0=0$, so $S_0$ has rank at most one. If $S_0=0$ then $A(X_0)=0$, contrary to Lemma~\ref{null}. After a change of basis $S_0=\operatorname{diag}(0,0,s)$ with $s\neq0$, and then $A(X_0)=M_0X_0S_0$ says
\[
 x_2\times x_3=0,\qquad x_3\times x_1=0,\qquad x_1\times x_2=s\,M_0x_3 .
\]
By Lemma~\ref{null}, $n=x_3$ is null, $W_0=L_n$ and $x_1\times x_2\in\CC n$. So $M_0n$ is a multiple of $n$. An eigenvector for a simple eigenvalue of a symmetric matrix is not null, since it is orthogonal to the other six generalized eigenvectors. Hence $\operatorname{disc}M_0=0$. Finally $S=\kappa\operatorname{adj}G$, and $\operatorname{adj}G_0\ne0$ when $G_0$ has rank two.
\end{proof}

\begin{calculation}\label{calc:den}
The program \path{denominators.py} works modulo the prime $998244353$.
\begin{enumerate}
\item At an integer diagonal $M_0$ with last entry $0$ and the others distinct, it checks that the square system $MX=A(X)R$, in the twelve graph coordinates of $X$ and the nine entries of $R$, has $21$ solutions with distinct planes, $c\ne0$ and invertible Jacobian.
\item At an integer diagonal $M_0$ whose only coincidence is $m_1=m_2$, it finds $19$ such solutions. At each of the two planes $L_n$, $n=e_1\pm\mathrm ie_2$, it considers the equations
\[
 d_X\bigl(c-\tfrac\kappa2\det G\bigr)=0,\qquad c-\kappa\det G=0
\]
in the twelve graph coordinates and $\kappa$. It checks that modulo the prime they hold at $L_n$ for some $\kappa\ne0$, with $c=\det G=0$, and that the $13\times13$ Jacobian is invertible.
\item It verifies formula \eqref{mixedz} below over $\QQ$.
\end{enumerate}
For the $21$ solutions in (1) and the $19$ in (2) the equations hold modulo the prime and the Jacobians are invertible. So by Hensel's lemma the solutions lift to solutions over an extension of the $p$-adic numbers, which embeds in $\CC$. The lifts are distinct and nonsingular.

The two solutions at the planes $L_n$ are exact. Let $n=e_1+\mathrm ie_2$; the other sign is the complex conjugate. By the proof of Lemma~\ref{null}, $L_n$ has the basis $x_1=e_4-\mathrm ie_7$, $x_2=e_5+\mathrm ie_6$, $x_3=n$ with $x_1\times x_2=2n$ and $x_i\times n=0$. So $A(X)=(0,0,2n)$ and $c=2\ip nn=0$. Since $M_0n=m_1n$ and $L_n$ is isotropic,
\[
 G=X^tM_0X=\operatorname{diag}(m_4-m_7,\ m_5-m_6,\ 0).
\]
Put $g=(m_4-m_7)(m_5-m_6)$, which is not zero. Then $\det G=0$, and $\operatorname{adj}G$ has the single nonzero entry $g$, in the last place. For every variation $\dot X=(\dot x_1,\dot x_2,\dot x_3)$,
\[
 dc=\operatorname{tr}(A^t\dot X)=2\ip n{\dot x_3},\qquad
 d\det G=\operatorname{tr}(\operatorname{adj}G\;dG)=2g\,m_1\ip n{\dot x_3}.
\]
In the program $m_1\neq0$. So both equations hold at $L_n$ with $\kappa=2/(m_1g)$. A change of basis $X\to XB$ multiplies $c$ by $\det B$ and $\det G$ by $(\det B)^2$. If $\kappa$ is divided by $\det B$, the equations are preserved, and so they also hold in graph coordinates. This solution has coordinates in $\QQ(\mathrm i)$. The solution found modulo the prime is its reduction, because $d\det G\neq0$ and so $\kappa$ is determined by the first equation. The determinant of the Jacobian at the exact solution is not zero, since its reduction is not zero.
\end{calculation}

The planes used are explicit. At a diagonal $M=\operatorname{diag}(m_i)$ with the Fano table there are seven \emph{coordinate planes}, spanned by the axes of a line, with $z=m_im_jm_k$. For each axis $a$ there are two \emph{mixed planes}. The three lines through $a$ give three pairs of axes. Order each pair $(b_k,b_k')$ so that $\{b_1,b_2,b_3\}$ is a line. The mixed planes are spanned by $e_{b_k}+t_ke_{b_k'}$ for two values $\pm(t_1,t_2,t_3)$ determined by \eqref{stat}, and with $u_k=m_{b_k'}/m_{b_k}$ both have
\begin{equation}\label{mixedz}
 z=m_{b_1}m_{b_2}m_{b_3}\,
 \frac{(u_1u_2u_3-u_1-u_2-u_3+2)^2+4(u_1-1)(u_2-1)(u_3-1)}{4(u_1-1)(u_2-1)(u_3-1)} .
\end{equation}
At $u_1=1$ the numerator is $(u_2-1)^2(u_3-1)^2$. So when $u_1\to1$ and the others stay different from $1$, this $z$ has a simple pole with nonzero coefficient $(u_2-1)(u_3-1)/4$.

\begin{proof}[Proof of Proposition~\ref{den}]
The second statement is Lemma~\ref{contact}, by compactness of the Grassmannian. For the first let $\mathcal E$ be an irreducible hypersurface of symmetric matrices along which the rational function $e_j$ has a pole. At a general point of $\mathcal E$ some $z_i$ is unbounded. By Lemma~\ref{contact} the hypersurface lies in $\det M=0$ or in $\operatorname{disc}M=0$, and both of these are irreducible. For the discriminant, a general matrix in it is $gBg^t$ with $g\in SO(7,\CC)$ and $B$ a block sum of a fixed kind of nondiagonalizable $2\times2$ block and a diagonal matrix.

Suppose the pole lies along $\det M=0$. At the matrix $M_0$ of Calculation~\ref{calc:den}(1) the $21$ solutions continue analytically to nearby $M$ by the implicit function theorem. They have $c\ne0$ at $M_0$, hence nearby. If $M$ is invertible then $MX$ is injective, so $R$ is invertible, and $G=X^tAR=cR$ shows that $\det G\ne0$. So they are the $21$ critical planes, and $z=c\det R$ is analytic at $M_0$. Thus $e_j$ is analytic at a point of the irreducible hypersurface, and has no pole along it.

Consider $\operatorname{disc}M=0$, and let $M_0$ be as in Calculation~\ref{calc:den}(2). Near $M_0$ there are $19$ analytic branches with finite $z$ and two analytic branches $(X,\kappa)$ near the planes $L_n$. On the last two, $f_\pm=\kappa c$ is analytic in $M$ and equals $1/z$ when nonzero. Move $M$ along the diagonal matrices so that $u_1=m_2/m_1\to1$. The two mixed planes belonging to the third axis on the line through $1$ and $2$ have $z\to\infty$ and hence converge to planes $L_n$. They go to different ones because each contact continues uniquely. By \eqref{mixedz}, both $f_+$ and $f_-$ vanish to first order along this line, so their differentials at $M_0$ are nonzero. In particular neither vanishes identically. So for general $M$ near $M_0$ all $21$ branches are critical planes, and as they are distinct there are no others. Near $M_0$ the discriminant is an analytic unit times $(a-b)^2+4h^2=g_+g_-$, where $\left(\begin{smallmatrix}a&h\\h&b\end{smallmatrix}\right)$ is the block of $M$, analytically split off, that belongs to the double eigenvalue and $g_\pm=a-b\pm2\mathrm ih$. By Lemma~\ref{contact}, $f_\pm$ vanishes only where $g_+g_-=0$. Since $f_\pm$ and $g_\pm$ have nonzero differentials, each of $f_+,f_-$ is a unit times $g_+$ or $g_-$. Complex conjugation at the real point $M_0$ exchanges the two contacts and also exchanges $g_+$ and $g_-$. Hence $f_+f_-$ is a unit times $g_+g_-$, and $\operatorname{disc}(M)\,e_j$ is analytic at $M_0$. So the pole of $e_j$ along the irreducible hypersurface $\operatorname{disc}M=0$ has order at most one.
\end{proof}

\begin{remark}
The matrix $M_0$ in Calculation~\ref{calc:den}(2) is a singular point of the discriminant, which is why two values $z$ become infinite there. At a general point of the discriminant only one does.
\end{remark}

We also need to know when a value $z$ can tend to zero for real forms.

\begin{lemma}\label{zero}
In $\mathcal X$ the points that are limits of general points with some $z\to0$ form a semialgebraic set of dimension at most $12$.
\end{lemma}
\begin{proof}
Work with the real form $\omega=\omega_M$ in the Euclidean frame. For a plane with basis $X$ let now $c=\omega(X)$, $G=X^tX$, and let $A$ be formed with the product of $\omega$. Critical planes satisfy $A=XB$ with $B=\kappa\operatorname{adj}G$, $\kappa=c/\det G$, and $\lambda=c\kappa$. Let $\lambda\to\infty$ and let $X\to X_0$. Then $B$ converges to a symmetric matrix $B_0$ and $c$ is bounded. Hence $\kappa\to\infty$ and $\operatorname{adj}G_0=0$, so $G_0$ has rank at most one.

If $G_0$ had rank one we could take $G=\operatorname{diag}(g,1)$ with a $2\times2$ matrix $g\to0$: after bounded changes of basis, $x_3$ has $\ip{x_3}{x_3}=1$ and $x_1,x_2$ are orthogonal to it for the bilinear form. Then $B$ has the block $\kappa\operatorname{adj}g$, whose determinant $\kappa^2\det g=\kappa c=\lambda$ is unbounded, a contradiction. So $W_0$ is isotropic. Also $\det B=\kappa^3(\det G)^2=c\lambda$ is bounded, hence $c\to0$.

Let $R_i$ be right multiplication by $e_i$ on the octonions $\RR^8$. These satisfy $R_iR_j+R_jR_i=-2\delta_{ij}$, and for $i,j,k$ distinct $R_iR_jR_k$ is symmetric with trace zero. Put $S_\omega=\sum_{i<j<k}\omega_{ijk}R_iR_jR_k$. The $35$ products are orthogonal for the trace form, since the trace of a product of two different ones vanishes up to the product of all seven $R_i$, which is $\pm1$ and needs seven factors. Thus $\omega\mapsto S_\omega$ is a linear isomorphism from $\Lambda^3V^*$ to the traceless symmetric $8\times8$ matrices.

Let $n_1,n_2,n_3$ be a basis of the isotropic space $W_0$, and complete it by an isotropic dual basis $\bar n_1,\bar n_2,\bar n_3$ and a unit vector $e$ orthogonal to all of these. There is a spinor $\psi\in\CC^8$, unique up to scale, killed by $R(n_1),R(n_2),R(n_3)$, and it is null for the bilinear form, because $R(\bar n_1)R(n_1)+R(n_1)R(\bar n_1)$ is a nonzero scalar and $R(n_1)$ is skew. Identify $\omega$ with a trivector. By $A(X_0)=X_0B_0$ we have $\omega(n_i,n_j,\cdot)\in W_0$, and $\omega(n_1,n_2,n_3)=0$. So $\omega$ contains no term $\bar n_i\wedge\bar n_j\wedge e$ and no term $\bar n_1\wedge\bar n_2\wedge\bar n_3$. Terms containing at least two of the $n_i$ act on $\psi$ as zero, terms $\bar n_i\wedge e\wedge n_j$ act as scalars since $R(e)\psi=\pm\mathrm i\psi$, and $\bar n_i\wedge\bar n_j\wedge n_k$ gives a multiple of $\delta_{jk}R(\bar n_i)\psi-\delta_{ik}R(\bar n_j)\psi$. The coefficients of the last terms are $\omega(n_i,n_j,\cdot)=\sum_{k,l}\varepsilon_{ijk}(B_0)_{lk}n_l$ up to normalization, so the total multiple of $R(\bar n_i)\psi$ is $\sum_{j,k}\varepsilon_{ijk}(B_0)_{jk}=0$. Therefore $S_\omega\psi=\mu\psi$.

The matrix $S_\omega$ is real and symmetric, so $\mu$ is real, and $\psi$, being null, is independent of its conjugate. So $\mu$ is a repeated eigenvalue. Symmetric matrices with a repeated eigenvalue form a set of codimension two. The set of positive forms is open and is, over the simple spectrum part, locally the product of $\mathcal X$ with $SO(7)$. This gives codimension at least two in $\mathcal X$.
\end{proof}

\section{Descent to the measurements}\label{sec:descent}

\begin{proposition}\label{descent}
Let $f$ be a polynomial in the entries of a complex symmetric matrix $M$. Suppose that there is a nonempty Zariski open set of matrices on which $F(M)=F(M')$ implies $f(M)=f(M')$. Then $f$ is a polynomial in the fourteen components of $F$. If $f_0,\dots,f_r$ are coprime polynomials in $14$ variables, each homogeneous for the weights of $F$, then $f_0\circ F,\dots,f_r\circ F$ have no common factor.
\end{proposition}

\begin{calculation}\label{calc:sec}
Let $F_0$ consist of the last thirteen components of $F$, as functions of a traceless symmetric matrix. On a $13$-dimensional space of traceless integer matrices with coordinates $x_1,\dots,x_{13}$ put
\[
 \Theta=\bigl(\partial F_{0,i}/\partial x_j\bigr),\qquad L=\det\Theta,\qquad
 \Xi=\sum_j(\partial_jL)(\operatorname{adj}\Theta)_{j1}.
\]
Then $L$ and $\Xi$ are homogeneous, of degree $69-13=56$ and $55+55=110$ unless zero. The program \path{section.py} computes the restriction of both to an affine line, modulo a prime near $2^{28}$ and again for another section modulo a prime near $2^{29}$. It finds degrees exactly $56$ and $110$ and greatest common divisor $1$.
\end{calculation}

The degrees are the largest possible, so they are also the degrees in characteristic zero, and the resultant on the line is nonzero. A common factor of $L$ and $\Xi$ over $\CC$ may be taken homogeneous. It cannot vanish at the direction of the line, because $L$ has full degree on the line, so it would restrict to a common factor of positive degree. Hence $L$ and $\Xi$ are coprime.

\begin{lemma}\label{nocontract}
On the section of Calculation~\ref{calc:sec}, extended by the scalar matrices, $F$ is dominant and maps no hypersurface into a set of codimension two or more.
\end{lemma}
\begin{proof}
The trace coordinate separates, so it is enough to treat $F_0$ on the $13$-dimensional section. It is dominant because $L\ne0$. Where $L\neq0$ it is a local isomorphism, so a contracted hypersurface is a component of $L=0$. At a general point of such a component $\Xi\ne0$. Therefore $dL\neq0$, the adjugate is nonzero, so $\Theta$ has rank $12$, and the first column of $\operatorname{adj}\Theta$ spans the kernel of $dF_0$ and is transverse to $L=0$. So $F_0$ has rank $12$ on the hypersurface.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{descent}]
First, $f$ is a rational function of $F$. Let $Y$ be the closure of the image of $(F,f)$ and $\pi:Y\to\CC^{14}$ the projection. Over a general point of $\CC^{14}$ the image of $(F,f)$ has one point, by hypothesis; here we use that the excluded matrices can be left out, as the hypothesis and conclusion concern general values. The image contains a dense open subset of the irreducible variety $Y$, so $\pi$ is birational.

Write $f=(a/b)\circ F$ with $a,b$ coprime polynomials. Restrict to the extended section. If $b$ is not constant then $b\circ F$ is not constant, by dominance. On a component of $b\circ F=0$ the identity $f\cdot(b\circ F)=a\circ F$ shows $a\circ F=0$. So a hypersurface is mapped into $\{a=b=0\}$, which has codimension at least two. This contradicts Lemma~\ref{nocontract}.

For the last statement, the $f_i\circ F$ are homogeneous, so a nonconstant common factor may be taken homogeneous too. Its restriction to the section is nonzero, because some $f_i\circ F$ is nonzero there, and has positive degree. So it vanishes on a hypersurface of the section, which $F$ maps into the common zero set of the $f_i$, of codimension at least two. This again contradicts Lemma~\ref{nocontract}.
\end{proof}

\section{All moments of the height are determined by the measurements}\label{sec:moments}

For positive $M$ let $\Delta=\det M$ and $\sigma_M=\sqrt\Delta\,\omega_M$. Let $(v,y)$ be a uniform orthonormal pair and $X_1,X_2,X_3$ independent standard Gaussian vectors in $\RR^7$. Put
\begin{equation}\label{Pm}
 \mathcal Y_m(M)=\mathbb E\,|\sigma_M(v,y,\cdot)|^{2m},\qquad
 \mathcal P_m(M)=\frac1{(2m)!}\mathbb E\,\sigma_M(X_1,X_2,X_3)^{2m}.
\end{equation}
The vector $\sigma_M(v,y,\cdot)$ is never zero, so $\mathcal Y_m$ is defined and entire in $m\in\CC$.

\begin{lemma}\label{Pbasic}
For integers $m\ge0$, $\mathcal P_m$ is a homogeneous polynomial of degree $4m$ in $M$. It is a positive constant, depending only on $m$, times $\Delta^mM_m(\omega_M)$, with $M_m$ as in \eqref{mom}, and
\begin{equation}\label{PQrel}
 \frac{\mathcal P_m}{(2m+1)!!}=c(m)\,\mathcal Y_m,\qquad c(m)=\frac{(m+1)(m+2)(2m+3)(2m+5)}{30}.
\end{equation}
\end{lemma}
\begin{proof}
Three Gaussian columns are a uniform orthonormal frame times an independent $3\times3$ matrix, which gives the statement about $M_m$. In the same way the moments of the height of $\sigma_M$ on three-planes are those of its Hodge dual on four-planes, and are constants times the Gaussian moments of the dual. For symmetric $B=M^{1/2}$ the dual of $\det(B)(B^{-1})^*C$ is $B^*({*C})$. So $\mathcal P_m$ is a constant times $\mathbb E\,({*C})(BY_1,\dots,BY_4)^{2m}$, a sum over pairings with $4m$ factors $M$. For \eqref{PQrel}, condition on $X_1,X_2$. Their squared area is a product of independent $\chi^2$ variables with $7$ and $6$ degrees of freedom, whose $m$-th moment is $4^m(7/2)_m(3)_m$, and $X_3$ contributes $(2m-1)!!$.
\end{proof}

Both sides make sense for complex symmetric $M$: $\mathcal P_m$ as a polynomial, and $\mathcal Y_m$ for all $m\in\CC$ and $M$ near $I$, where $\sigma_M(v,y,\cdot)$ has bilinear square near $1$. We use $\mathcal Y_m(rM)=r^{4m}\mathcal Y_m(M)$ to define $\mathcal Y_m(D+tI)$ for large positive $t$.

\begin{theorem}\label{moments}
There is a nonempty Zariski open set of complex symmetric matrices on which $F(M)=F(M')$ implies $\mathcal P_m(M)=\mathcal P_m(M')$ for all $m\geq0$.
\end{theorem}

The proof fills the rest of the section. We may assume $\operatorname{tr}M=0$ after a shift, as the theorem will be proved for all shifts together. Let $D$ be a matrix with distinct eigenvalues $d_1,\dots,d_7$. It has a complex orthonormal eigenframe, because its eigenvectors are mutually orthogonal and so not null. We describe $D$ by $d$ and by the table $C_{ijk}$ in that frame, and write $M=D+tI$, $\Delta(t)=\prod(d_i+t)$.

\subsection*{What the measurements determine}
Since $\sum_iC_{iab}^2=1$ for $a\neq b$, one has $\operatorname{tr}K(M)=e_2(M)$ and
\begin{equation}\label{Kshift}
 K(D+tI)=K(D)+t(\operatorname{tr}(D)I-D)+3t^2I .
\end{equation}
Equal measurements give equal $d_i$, after ordering, and then equal $K(D)_{ii}$, by the Vandermonde matrix of the $Q_j$ with $0\le j\le6$. So all $P_i(M),Q_i(M)$ are equal at every shift.

Let $t_i=-d_i$ and $\tau=t-t_i$. Split $V=\CC e_i\oplus V_i$, and let $M_\perp$ be the restriction of $M$ to $V_i$, $\Delta_\perp=\det M_\perp$ and $S=M_\perp^{-1/2}$. In the splitting $C=e_i^*\wedge J+\Omega$, where $J(x,y)=\ip{e_i\times x}y$, and
\begin{equation}\label{split}
 \sigma_M=e_i^*\wedge\alpha+\sqrt\tau\,\beta,\qquad \alpha=\sqrt{\Delta_\perp}\,S^*J,\quad \beta=\sqrt{\Delta_\perp}\,S^*\Omega .
\end{equation}
Let $\lambda_1,\lambda_2,\lambda_3$, in this section only, be the squared block sizes of the skew form $\alpha$ at $\tau=0$: its matrix $A$ satisfies $\det(I+\mathrm i\sqrt l\,A)=\prod(1-l\lambda_h)$. Computing $\frac12\|A\|^2$, $\det A$ and $\frac12\|A^{-1}\|^2$ gives their elementary symmetric functions
\begin{equation}\label{roots}
 \mathcal Z(M)=\!\!\sum_{i<j<k}\!C_{ijk}^2\!\!\prod_{h\ne i,j,k}\!\!m_h,\qquad \operatorname{tr}(\operatorname{adj}(M)K(M)),\qquad e_6(M)^2
\end{equation}
at $t=t_i$, where $m_h=d_h+t$. So these three are equal for equal measurements once $\mathcal Z$ is. We require that for each $i$ the three numbers $\lambda_h$ be distinct and nonzero. This condition depends only on $F$ and defines a nonempty open set. At a Fano table the $\lambda_h$ are the three products of the four $m_a$ outside one of the lines through $i$.

\begin{lemma}\label{four}
For $m\le4$, equal measurements give $\mathcal P_m(D+tI)=\mathcal P_m(D'+tI)$ for all $t$. Also $\mathcal Z$ is a polynomial in the $P_i,Q_i$.
\end{lemma}

\begin{calculation}\label{calc:eight}
The program \path{eighth_moment.py} works with polynomials on symmetric $7\times7$ matrices invariant under $G_2$. By the Weyl character formula their dimensions in degrees $0,\dots,9$ are $1,1,2,4,7,11,20,31,49,77$. The program evaluates a list of invariants at $100$ rational points. The rank is $77$, so these points separate invariants of degree $9$. The $67$ monomials of degree $9$ in $P_1,\dots,P_7,Q_1,\dots,Q_6$ together with $H$ are independent. In degrees $0,\dots,5$ the numbers of monomials are $1,1,2,4,7,11$. Write $h_m(a,b,c)=[x^m](1-ax+bx^2-cx^3)^{-1}$ and
\[
 U_4=\Delta^{-1}\bigl(\mathcal P_4-9!!\,h_4(\mathcal Z,\operatorname{tr}(\operatorname{adj}(M)K),e_6^2)\bigr).
\]
Solving at the points over $\QQ$, the program finds $U_4=420H+(\text{a polynomial in }P_i,Q_i)$. It also finds that $P_1\cdot\frac{d}{dt}H(M+tI)|_{t=0}$ is a polynomial in the $P_i,Q_i$.
\end{calculation}
\begin{proof}[Proof of Lemma~\ref{four}]
At $\tau=0$ rotate the three Gaussian columns so that their $e_i$-row is $(r,0,0)$. Then $\sigma_M(X_1,X_2,X_3)=r\,\alpha(y,z)$ with independent Gaussian $y,z\in\RR^6$, and $r$ is a $\chi$ variable with $3$ degrees of freedom. Since $\mathbb E\,e^{\sqrt l\,\alpha(y,z)}=\prod(1-l\lambda_h)^{-1}$ and $\mathbb Er^{2m}=(2m+1)!!$, we get
\begin{equation}\label{base}
 \mathcal P_m/(2m+1)!!=h_m(\mathcal Z,\operatorname{tr}(\operatorname{adj}(M)K),e_6^2)\quad\text{when }\det M=0,
\end{equation}
first for real $M\geq0$ of rank $6$ and then identically, because these are Zariski dense in the irreducible hypersurface $\det M=0$. So $\mathcal P_m=(2m+1)!!\,h_m+\Delta U_m$ with $U_m$ an invariant polynomial of degree $4m-7$. By the calculation every invariant of degree at most $5$ is a polynomial in $P_i,Q_i$. This applies to $\mathcal Z$, $U_2$ and $U_3$, and $U_1=0$. Also $\operatorname{tr}(\operatorname{adj}(M)K)$ is a polynomial in $P_i,Q_i$ by Cayley--Hamilton and $\operatorname{tr}K=e_2$. This settles $m\leq3$, and $m=4$ at $t=0$. By the last statement of the calculation $H(D+tI)-H(D)$ is determined as well, where we use that $P_1(D+tI)\not\equiv0$.
\end{proof}

\subsection*{The induction}
Fix $D,D'$ with equal measurements, in the open set described above, and let $\delta$ denote the difference of two values. We follow four integers.
\begin{center}
\begin{tabular}{cl}
\toprule
$n$&$\delta\mathcal Y_m(D+tI)=0$ for $m=0,\dots,n$\\
$k$&$\Delta(t)^k$ divides $\delta\mathcal P_m(D+tI)$ for all integers $m\ge0$\\
$j$&$\delta\mathcal Y_{-3-a}(D+tI)=0$ for $a=0,\dots,j$\\
$r$&$[s^b]\,\delta\mathcal Y_m(I+sD)=0$ for $b=0,\dots,r$ and all $m\in\CC$\\
\bottomrule
\end{tabular}
\end{center}
At the start $n=4$ by Lemma~\ref{four}, $k=1$ by \eqref{base}, $j=-1$ (no condition) and $r=0$, as $\mathcal Y_m(I)=1$.

\begin{proposition}\label{rules}
If the conditions hold for $(n,k,j,r)$, they also hold after each of these replacements:
\begin{align}
 r&\to n+j+\lfloor r/3\rfloor+2,\label{r1}\\
 n&\to\lfloor(7k+r)/4\rfloor,\label{r2}\\
 j&\to\lfloor(7k+r+6)/14\rfloor,\label{r3}\\
 k&\to k+1\quad\text{if }n+j\ge3k+2.\label{r4}
\end{align}
\end{proposition}
\begin{proof}[Proof of Theorem~\ref{moments} from Proposition~\ref{rules}]
Apply the rules repeatedly, keeping only improvements. Suppose the process stops, and put $q=n+j$. Then
\[
 r\ge\tfrac32q+2,\qquad n\ge\tfrac{7k+r-3}4,\qquad j\ge\tfrac{7k+r-7}{14},
\]
because $r\ge q+2+\frac{r-2}3$. Adding the last two gives $q\ge\frac{9k}4+\frac{9r}{28}-\frac54$, and with the first $29q\ge126k-34$. As \eqref{r4} does not apply, $q\le3k+1$. So $39k\le63$ and $k=1$. But $n\ge4$ and $r\ge1$ give $j\ge1$ by \eqref{r3} and $q\ge5$, a contradiction. So the indices are unbounded, and \eqref{r1}, \eqref{r2} make $n$ unbounded. (With $n=3$ at the start the rules do stop, at $(3,1,1,\cdot)$. The fourth moment $\mathcal P_4$ is needed.)
\end{proof}

\subsection*{The first two rules}
The coefficient $[s^b]\mathcal Y_m(I+sD)$ is a polynomial in $m$ of degree at most $b$, by the binomial series. By homogeneity, its difference vanishes at $m=0,\dots,n$ and $m=-3,\dots,-3-j$. The next lemma adds $\lfloor r/3\rfloor+1$ zeros $m=-\frac72-a$, $0\le3a\le r$: after division by the common factor $\det(I+sD)^{m+3/2}$, agreement through order $3a$ is agreement. A polynomial of degree at most $n+j+\lfloor r/3\rfloor+2$ with one more zero than that is zero. This is \eqref{r1}. Given $r$, $\delta\mathcal P_m(D+tI)$ has degree at most $4m-r-1$ in $t$. If this is less than $7k$ it vanishes, by divisibility. This is \eqref{r2}.

\begin{lemma}\label{zonal}
At $m=-\frac72-a$ with an integer $a\geq0$, $\det(I+sD)^{-m-3/2}\mathcal Y_m(I+sD)$ is a polynomial in $s$ of degree at most $3a$.
\end{lemma}
\begin{proof}
The coefficients are polynomial in the input, so let it be real. For $m>0$ change variables from a plane $W$ to $M^{-1/2}W$, with orthonormal basis $X=(x,y,z)$. Since $\sigma_M(W)^2=\Delta C(X)^2/\det(X^tMX)$ and the Jacobian is $\Delta^{3/2}\det(X^tMX)^{-7/2}$,
\[
 \mathcal Y_m(M)=\Delta^{m+3/2}\,\mathbb E_m\det(X^tMX)^{-\mu},\qquad\mu=m+\tfrac72,
\]
where $\mathbb E_m$ is the average over frames with weight proportional to $|C(X)|^{2m}$. Let $L=X^tDX$, a real symmetric $3\times3$ matrix. Its zonal expansion is
\[
 \det(I+sL)^{-\mu}=\sum_\lambda(-s)^{|\lambda|}[\mu]_\lambda c_\lambda Z_\lambda(L),\qquad
 [\mu]_\lambda=(\mu)_{\lambda_1}(\mu-\tfrac12)_{\lambda_2}(\mu-1)_{\lambda_3}.
\]
Here $\lambda$ runs over partitions with at most three parts, $c_\lambda=1/|\lambda|!$ and $Z_\lambda$ are the zonal polynomials of real symmetric $3\times3$ matrices. This is \cite[(35.4.1), (35.8.1), (35.8.3)]{DLMF} for matrices of order three. It is stated there for $-sL$ between $0$ and $I$, and it holds as an identity of power series in $s$ for all $L$, since the coefficients are polynomials in $L$. By \cite[(35.4.3)]{DLMF}, $Z_\lambda(L)$ is a constant times the average over rotations of the frame of $\Delta_1^{\lambda_1-\lambda_2}\Delta_2^{\lambda_2-\lambda_3}\Delta_3^{\lambda_3}$, with $\Delta_i$ the leading minors of $L$. Only $\Delta_3$ involves $z$, and it is quadratic in $z$. Given $x,y$, whose law does not depend on $m$, the square of the coordinate of $z$ along $x\times y$ has a beta distribution with parameters $(m+\frac12,2)$, and the rest of $z$ has uniform direction. So the averages are rational in $m$ with denominator dividing $(m+\frac52)_{\lambda_3}$. At $m=-\frac72-a$ this has at most a simple zero, and only if $\lambda_3\ge a+2$. There $\mu=-a$. The factor $(\mu)_{\lambda_1}$ vanishes if $\lambda_1\ge a+1$, and $(\mu-1)_{\lambda_3}$ vanishes if $\lambda_3\ge a+2$. So every term with $\lambda_1>a$ vanishes on continuation in $m$, and the others have $|\lambda|\le3a$.
\end{proof}

\subsection*{Expansion at a singular shift}
We now study one input near $t_i$. More generally let $\alpha(\tau),\beta(\tau)$ be power series with values in the two- and three-forms on $\RR^6$ or $\CC^6$, let $A(\tau)$ be the matrix of $\alpha$, and $B_h(\tau)$ that of $\beta(h,\cdot,\cdot)$. Put $\sigma=e^*\wedge\alpha+\sqrt\tau\beta$ and define $\mathcal P_m$ by \eqref{Pm}. Let
\[
 d_b(m)=\prod_{a=1}^b(2m+3-2a),\qquad
 \mathcal H_b(l)=\sum_{m\ge0}d_b(m)\,[\tau^b]\frac{\mathcal P_m}{(2m+1)!!}\;l^m .
\]
Note that $d_b(m)\ne0$ for integers $m$. Put $\mathcal F(l)=\prod_h(1-l\lambda_h)$, $\theta=l\,d/dl$ and, with a standard Gaussian $h\in\RR^6$,
\[
 \mathcal W_b(l,\tau)=[u^{2b}]\,\mathbb E_h\det\bigl(I+\mathrm i\sqrt l\,(A(\tau)+uB_h(\tau))\bigr)^{-1}.
\]
\begin{lemma}\label{Hb}
If $\det A(0)\neq0$, then
\begin{equation}\label{HW}
 \mathcal H_b=\sum_{b'=0}^b\ \prod_{a=b'+1}^b(2\theta+3-2a)\;[\tau^{b-b'}]\,\mathcal W_{b'}(l,\tau).
\end{equation}
It is a rational function with denominator dividing $\mathcal F^{2b+1}$, and is $O(l^{-3})$ at infinity. In particular $\mathcal H_0=1/\mathcal F$.
\end{lemma}
\begin{proof}
For a skew $6\times6$ matrix $L$ with squared block sizes $\nu_h$ let $\mathcal G_m(L)=[l^m]\prod(1-l\nu_h)^{-1}$, so $\mathbb E(y^tLz)^{2m}=(2m)!\,\mathcal G_m(L)$. Rotating as before, $\sigma(X_1,X_2,X_3)=y^t(rA+\sqrt\tau B_h)z$. So
\begin{equation}\label{intm}
 \frac{\mathcal P_m}{(2m+1)!!}=\sum_{b}\tau^b\,\frac{\mathbb Er^{2m-2b}}{\mathbb Er^{2m}}\,[u^{2b}]\mathbb E_h\mathcal G_m(A+uB_h)
 =\sum_b\frac{\tau^b}{d_b(m)}[u^{2b}]\mathbb E_h\mathcal G_m(A+uB_h).
\end{equation}
Multiplying by $d_b(m)l^m$ and using $d_b/d_{b'}=\prod_{b'<a\le b}(2m+3-2a)$ gives \eqref{HW}. The determinant in $\mathcal W_b$ is a polynomial in $l$ of degree at most $3$, and so is each of its coefficients in $u$. Its value at $u=0$ has degree exactly $3$ near $\tau=0$. So $\mathcal W_{b'}$ has denominator $\det(I+\mathrm i\sqrt lA(\tau))^{2b'+1}$ and is $O(l^{-3})$. Each derivative in $\tau$ or $l$ raises the pole order by at most one and preserves $O(l^{-3})$.
\end{proof}

\begin{lemma}\label{pole}
Suppose two inputs have the same $\mathcal H_a$ for $a<b$, with $b\geq1$, and $\mathcal F$ has three distinct finite roots. Then $\mathcal F^{\,b+2}\,\delta\mathcal H_b$ is a polynomial.
\end{lemma}
\begin{proof}
By partial fractions $[\tau^b]\mathcal P_m/(2m+1)!!=\sum_h\lambda_h^mR_{b,h}(m)$, where $d_bR_{b,h}$ is a polynomial in $m$ of degree at most $2b$ and $R_{0,h}$ is a nonzero constant. A pole of order $s$ of $\mathcal H_b$ at $1/\lambda_h$ corresponds to degree $s-1$ of $d_bR_{b,h}$. We claim that for a single input and every $h$
\begin{equation}\label{logl}
 [\tau^b]\log\Bigl(1+\sum_{a\ge1}\frac{R_{a,h}(m)}{R_{0,h}}\tau^a\Bigr)=O(m),\qquad m\to\infty .
\end{equation}
Given this, subtract the identities for the two inputs. The terms with $a<b$ cancel, so $\delta R_{b,h}=O(m)$ and $d_b\,\delta R_{b,h}$ has degree at most $b+1$. This is the assertion.

The coefficients of $m^2,m^3,\dots$ in the expansion of the left side of \eqref{logl} at $m=\infty$ are rational functions of the coefficients of $\alpha,\beta$ and $\lambda_h$. The pairs of a skew form and one of its $\lambda_h$ form an irreducible variety, since rotations permute the blocks. So it suffices to prove \eqref{logl} for real polynomials $\alpha,\beta$ in $\tau$, when $\lambda_h$ is the largest and the $\lambda$'s are distinct and positive.

Write $\tau=\epsilon^2$, and let $g_\epsilon(W)$ be the squared height of $\sigma$ on real three-planes. Then $\mathcal P_m$ is a factor depending only on $m$ times $I_m(\epsilon)=\int g_\epsilon^m\,dW$. A plane contains two orthonormal vectors of $\RR^6$ and a third unit vector, so the maximum of $g_0$ is $\lambda_h$, attained only at the sum of $\RR e$ and the block plane. It is nondegenerate. In the direction $e$ this is clear. Moving the block plane by a $2\times2$ graph $Y$ into another block changes the height $\rho$ on it by $\rho'\det Y-\frac12\rho\operatorname{tr}(Y^tY)$ with $|\rho'|<|\rho|$. So for small $\epsilon$ there is a unique maximum, analytic in $\epsilon$, with value $g^*(\epsilon)$. In a chart $w$ of dimension $12$ centered at the maximum, $\log(g_\epsilon/g^*)$ lies between two negative multiples of $|w|^2$, and its derivatives in $\epsilon$ are $O(|w|^2)$. Hence the $a$-th derivative of $(g_\epsilon/g^*)^m$ is bounded by a constant times $(1+m|w|^2)^ae^{-c\,m|w|^2}$, and the region outside the chart is exponentially small. So $g^*(\epsilon)^{-m}I_m(\epsilon)$ and its derivatives at $0$ are $O(m^{-6})$, and its value at $0$ is at least a constant times $m^{-6}$. Therefore every Taylor coefficient of
\[
 \log\frac{I_m(\epsilon)}{I_m(0)}=m\log\frac{g^*(\epsilon)}{g^*(0)}+\log\frac{g^*(\epsilon)^{-m}I_m(\epsilon)}{g^*(0)^{-m}I_m(0)}
\]
is $O(m)$. The left side of \eqref{logl} differs from the coefficient of $\epsilon^{2b}$ here by exponentially small terms, since the other $\lambda$'s are smaller. Being the expansion of a rational function of $m$, it is $O(m)$.
\end{proof}

\subsection*{Negative parameters at a singular shift}
We return to \eqref{split}. Define numbers $\mathsf a_b(-3-a)$, for $a\ge0$, by
\begin{equation}\label{neg}
 [l^{-3-a}]_\infty\mathcal H_b(l)=-\,d_b(-3-a)\,c(-3-a)\,\mathsf a_b(-3-a),
\end{equation}
where the coefficient is taken in the expansion at $l=\infty$. The factors on the right are not zero. By Lemma~\ref{Hb}, $\mathsf a_b(-3-a)$ is a rational function of $d$ and the table.

\begin{lemma}\label{reg}
Let the input be real and let $d_i$ be the smallest eigenvalue. For small $\tau>0$ and $m=-3-a$,
\[
 \mathcal Y_m(D+tI)=\sum_{b\ge0}\mathsf a_b(m)\tau^b+\tau^{m+3/2}\,(\text{a power series in }\tau).
\]
\end{lemma}
\begin{proof}
For an invertible real skew $L$ and $m\in\CC$ put $\mathcal G_m(L)=\binom{m+2}2\mathbb E_p(\sum p_h\nu_h)^m$ with $p$ uniform on the simplex. This is the divided difference of $x^{m+2}$ at $\nu_1,\nu_2,\nu_3$, that is, a contour integral
\[
 \mathcal G_m(L)=\frac1{2\pi\mathrm i}\oint\frac{x^{m+2}\,dx}{\prod_h(x-\nu_h)} .
\]
It agrees with the earlier definition at integers $m\ge0$, and is analytic in $L$ and $m$. Taking residues of $x^{m+2}/\prod(x-\nu_h)$, with $x=1/l$, gives
\begin{equation}\label{Gneg}
 \mathcal G_{-3-a}(L)=-[l^{-3-a}]_\infty\prod_h(1-l\nu_h)^{-1}.
\end{equation}
For real $m>0$ we have $\mathbb E|y^tLz|^{2m}=\Gamma(2m+1)\mathcal G_m(L)$, because given $y$ this is a normal moment times $|Ly|^{2m}$, and the squared block lengths of a uniform direction are uniform on the simplex.

The matrix $A+uB_h$ is invertible for all real $h,u$. Indeed for a unit vector $w\in\RR^6$ the skew map $\Omega(w,\cdot,\cdot)$ is the product with $w$ on the four-space orthogonal to $e_i,w,e_i\times w$, and zero on $w,e_i\times w$. It anticommutes with $J$. So $\det(J+u\Omega(w,\cdot,\cdot))=(1+u^2)^2$ and
\begin{equation}\label{detAB}
 \det(A+uB_h)=\Delta_\perp^2\,(1+u^2|Sh|^2)^2 .
\end{equation}
Let $\mathcal B(m,\tau,v)$ be the average of $\mathcal G_m(A+\sqrt vB_w)$ over unit vectors $w$. For $m>0$ rotate the Gaussian columns as before. With the weight $r^{2m}$, $r^2/2$ has a gamma distribution of shape $\kappa=m+\frac32$, and $|h|^2/2$ one of shape $3$. So the density of $x=|h|^2/r^2$ is $\frac12(\kappa)_3\,x^2(1+x)^{-3-\kappa}$, and with $v=\tau x$
\begin{equation}\label{radial}
 c(m)\mathcal Y_m=\tfrac12(\kappa)_3\;\tau^{\kappa}\int_0^\infty v^2(v+\tau)^{-3-\kappa}\,\mathcal B(m,\tau,v)\,dv .
\end{equation}
Here \eqref{PQrel} holds for real $m>0$ by the same proof. We continue both sides in $m$ to $-3-a$. Split the integral at a small $\eta>0$.

\emph{The part $v\ge\eta$} continues meromorphically with no pole at $-3-a$, and is analytic in $\tau$ near $0$. On bounded intervals this is clear. For large $v$ put $q=v^{-1/2}$. The squared block sizes of $B_w+qA$ are, by \eqref{detAB} and since $B_w$ has rank four, one simple root $q^2\nu(q)$ with $\nu(0)>0$ and two roots bounded away from zero. Separating the contours,
\[
 \mathcal G_m(A+\sqrt vB_w)=v^m\,\mathcal U(m,\tau,q,w)+v^{-2}\,\mathcal V(m,\tau,q,w)
\]
with $\mathcal U,\mathcal V$ analytic in $q$. After averaging over $\pm w$ they are even in $q$. So the integrand has an expansion in $v^{-5/2-g}$ and $v^{-m-9/2-g}$ with integers $g\ge0$. Integrate finitely many terms explicitly. Poles occur only at $m=-\frac72-g$. This part contributes $\tau^\kappa$ times a power series.

\emph{The part $v\le\eta$.} Expand $\mathcal B=\sum_bB_b(m,\tau)v^b$. Writing $v^{2+b}=((v+\tau)-\tau)^{2+b}$ and integrating shows that
\[
 \tau^\kappa\int_0^\eta v^{2+b}(v+\tau)^{-3-\kappa}dv=\tau^b\,\frac{\Gamma(3+b)\Gamma(\kappa-b)}{\Gamma(3+\kappa)}+\tau^\kappa(\text{a power series in }\tau).
\]
The first coefficient is found for $\kappa>b$ by letting $\eta\to\infty$, and then for all nonintegral $\kappa$ by continuation. For small $\eta$ the sum over $b$ converges for small $\tau$. Since $\mathbb E|h|^{2b}=2^b(3)_b$ and $d_b(m)=2^b\Gamma(\kappa)/\Gamma(\kappa-b)$, the part with integral powers is
\[
 c(m)\sum_b\tau^b\,(\text{coefficient})=\sum_b\frac{\tau^b}{d_b(m)}\,[u^{2b}]\mathbb E_h\mathcal G_m(A(\tau)+uB_h(\tau)).
\]
This is \eqref{intm} at $m=-3-a$. By \eqref{Gneg} the same computation as for \eqref{HW}, with coefficients at infinity in place of coefficients at zero, identifies the coefficient of $\tau^b$ with $\mathsf a_b(m)$ in \eqref{neg}.
\end{proof}

\subsection*{Negative parameters for all shifts}
\begin{lemma}\label{recip}
For $M$ near a positive multiple of $I$ and an integer $a\ge0$,
\[
 \Delta^{a+3/2}\mathcal Y_{-3-a}(M)=\binom{a+2}2^{-1}\mathbb E_{x\in S^6}\,q^{-3/2}\,h_a\bigl(B,\,q\ell,\,q^2\Delta\bigr),
\]
where $q=x^tMx$, $\ell=\Delta\,x^tK(M^{-1})x$ and $B=q\,x^tK(M)x-(x\times Mx)^tM(x\times Mx)$.
\end{lemma}
\begin{proof}
It suffices to treat positive $M$. Put $v=M^{1/2}x/\sqrt q$, with Jacobian $\sqrt\Delta\,q^{-7/2}$ on the sphere. The skew form $\sigma_M(v,\cdot,\cdot)$ has matrix $\sqrt{\Delta/q}\;\Lambda$, $\Lambda=M^{-1/2}J_xM^{-1/2}$, $J_x=x\times\cdot$. Let $\nu_h$ be the squared block sizes of $\Lambda$ on the orthogonal complement of $v$. For uniform $y$ the squared block lengths $p_h$ are uniform on the simplex. The substitution $p_h=(s_h/\nu_h)/\sum_g(s_g/\nu_g)$ has Jacobian $(\prod\nu_h)^{-1}(\sum s_h/\nu_h)^{-3}$, so
\[
 \mathbb E_p\Bigl(\sum p_h\nu_h\Bigr)^{-3-a}=\frac{1}{\prod\nu_h}\,\mathbb E_s\Bigl(\sum s_h/\nu_h\Bigr)^a=\frac1{\prod\nu_h}\binom{a+2}2^{-1}h_a\bigl(\text{elementary functions of }1/\nu_h\bigr).
\]
On $x^\perp$ the inverse of the compression of $M^{-1}$ is $M'=M-Mxx^tM/q$, and $J_x^{-1}=-J_x$ there. So the numbers $1/\nu_h$ are the squared block sizes of $M'^{1/2}J_xM'^{1/2}$. Their product is $\det M'=\Delta/q$, their sum is $x^tK(M')x=x^tK(M)x-(x\times Mx)^tM(x\times Mx)/q=B/q$, and their second elementary function is the product times $\sum\nu_h=x^tK(M^{-1})x$, that is $\ell/q$. Collecting the powers of $\Delta$ and $q$ gives the formula.
\end{proof}

Let $G_a(t)=\Delta(t)^{a+3/2}\mathcal Y_{-3-a}(D+tI)$ for large $t$, and
\[
 R_{a,L}(t)=\sqrt{\Delta(t)}\,\frac{d^L}{dt^L}G_a(t).
\]
\begin{lemma}\label{rat}
$R_{a,3a+2}$ is a rational function of $t$ with poles only at $t_1,\dots,t_7$, and its coefficients are rational in the input. For two inputs with equal measurements the same holds for $\delta R_{a,3a+1}$. At each $t_i$ the Laurent series are
\begin{equation}\label{laurent}
 \sqrt\Delta\,\frac{d^L}{dt^L}\Bigl(\Delta^{a+3/2}\sum_{b\ge0}\mathsf a_b(-3-a)\tau^b\Bigr),
\end{equation}
with $L=3a+2$, and for the difference with $L=3a+1$ and $\delta\mathsf a_b$ in place of $\mathsf a_b$.
\end{lemma}
\begin{proof}
Give $t$ weight $1$ and a monomial of degree $2g$ in $x$ weight $g$, and use $x^tx=1$. By \eqref{Kshift} and
\[
 (x\times Mx)^tM(x\times Mx)=(x\times Dx)^tD(x\times Dx)+t\bigl(x^tD^2x-(x^tDx)^2\bigr),
\]
$q,B,\ell,\Delta$ have weights at most $1,3,5,7$. Their parts of top weight depend only on $d$. In $B$ the table enters only through $q\,x^tK(D)x$ and $(x\times Dx)^tD(x\times Dx)$, which have weight at most $2$. In $\ell$ the entries of $\Delta K(M^{-1})$ are polynomials in $t$ of degree $5$. Since $M^{-1}=t^{-1}(I-t^{-1}D+\cdots)$, \eqref{Kshift} shows that the coefficients of $t^5$ and $t^4$ do not involve the table, and the other terms of $\ell$ have weight at most $4$. So $h_a(B,q\ell,q^2\Delta)$, as a polynomial in $t$ and $x$, has weight at most $3a$, and the difference for two inputs with the same $d$ has weight at most $3a-1$.

Consider a term $t^gp(x)q^{-3/2}$ with $p$ of degree $2f$. If $L\ge g+f+2$, then in $d^L/dt^L$ at least $f+2$ derivatives fall on $q^{-3/2}$. We obtain integrals over the sphere of $p(x)q^{-7/2-f-e}$ with $e\ge0$, and we may multiply $p$ by $(x^tx)^e$. By radial integration this is a constant times $\int pe^{-q/2}(x^tx)^e\,dx$ over $\RR^7$, that is $\Delta^{-1/2}$ times a polynomial in the entries of $M^{-1}$. This proves rationality for large $t$, also for complex $D$, as $\operatorname{Re}M$ is then positive.

For \eqref{laurent} with $L=3a+2$, let first the input be real and $d_i$ smallest. Insert Lemma~\ref{reg}. The second series becomes, after multiplication by $\Delta^{a+3/2}$, a series with integral powers of $\tau$, and after differentiation and multiplication by $\sqrt\Delta$ it has only half-integral powers. These are absent from a rational function. Both sides of \eqref{laurent} have coefficients rational in $d$ and polynomial in the table, so the equality holds for all inputs. For the difference, both $\delta R_{a,3a+1}$ and the series \eqref{laurent} with $L=3a+1$ solve $(\frac d{dt}-\frac{\Delta'}{2\Delta})Y=\delta R_{a,3a+2}$. Their difference is a multiple of $\sqrt\Delta$ and a Laurent series in $\tau$, so it is zero.
\end{proof}

\subsection*{The last two rules}
\emph{Rule \eqref{r3}.} By the condition on $k$, $\delta\mathcal H_b=0$ for $b<k$ at every $t_i$, so $\delta\mathsf a_b(-3-a)=0$ for $b<k$ and all $a$. By \eqref{laurent}, $\delta R_{a,3a+1}$ vanishes at $t_i$ to order at least $k+1-2a$ (a negative number means a pole). By homogeneity $G_a$ is $t^{3a-3/2}$ times a power series in $1/t$, and the condition on $r$ gives $\delta G_a=O(t^{3a-5/2-r})$. Hence $\delta R_{a,3a+1}=O(t^{-r})$. So $\Delta^{2a-1-k}\delta R_{a,3a+1}$ is a polynomial in $t$, and it tends to zero at infinity if $7(2a-1-k)<r$, that is, if $14a\le7k+r+6$. Then $\delta R_{a,3a+1}=0$, and $\delta G_a$ is a polynomial. As its expansion at infinity has only half-integral powers, it is zero.

\emph{Rule \eqref{r4}.} For $a\le j$ we have $\delta R_{a,3a+2}=0$. By \eqref{laurent} all $\delta\mathsf a_b(-3-a)$ vanish, since the derivatives of a nonzero series with half-integral powers are not zero. By \eqref{neg}, $\delta\mathcal H_k=O(l^{-4-j})$ at infinity. By the condition on $k$ and Lemma~\ref{pole}, $\mathcal F^{k+2}\delta\mathcal H_k$ is a polynomial, of degree at most $3(k+2)-4-j=3k+2-j$. By the condition on $n$ it is divisible by $l^{n+1}$. If $n+j\ge3k+2$ it is zero. As $d_k(m)\ne0$, the coefficients of $\tau^k$ in $\delta\mathcal P_m$ vanish for all $m$ at each $t_i$, and $\Delta^{k+1}$ divides $\delta\mathcal P_m$. This completes the proof of Proposition~\ref{rules} and of Theorem~\ref{moments}.

\section{From the distribution of heights to the critical values}\label{sec:period}

For a complex form $\omega$ let $f_\omega(W)=\omega(p)^2/\ip pp$, where $p$ is a Plücker vector of $W$, and define the moments
\begin{equation}\label{mom}
 M_n(\omega)=\int_{\Gr(3,\RR^7)}f_\omega(W)^n\,dW,\qquad n\ge0,
\end{equation}
with the invariant probability measure. These are polynomials in the coefficients of $\omega$. Let $\Pi_\omega(z)$ be the monic polynomial whose roots are the $21$ critical values $\lambda$ of a general form.

\begin{theorem}\label{period}
There is a nonempty Zariski open set $U$ of complex three-forms such that, for $\omega,\omega'\in U$, equality of all moments implies $\Pi_\omega=\Pi_{\omega'}$. The coefficients of $\Pi_\omega$ are rational functions of finitely many moments.
\end{theorem}

Only one real critical value is used directly. The other twenty follow from irreducibility.

\begin{proof}
Let $U$ consist of the general forms that also satisfy the transversality condition stated below. It is made smaller once at the end.

\emph{The Cauchy transform.} For large $|z|$ put
\[
 \mathcal L_\omega(z)=\sum_{n\ge0}\frac{M_n(\omega)}{z^{n+1}}=\int_{\Gr(3,\RR^7)}\frac{dW}{z-f_\omega(W)} .
\]
We claim that for general $\omega$ this germ continues analytically along every path in $\CC$ that avoids $0$ and the roots of $\Pi_\omega$. Let $Y=\Gr(3,V_\CC)$ and let $B\subset Y$ be the divisor of planes with degenerate metric. In a local frame write $g$ for the Gram determinant and $u=\omega(p)$. The unit Plücker vectors form a double cover of $Y\setminus B$, homogeneous under $SO(7,\CC)$ with stabilizer $SO(3,\CC)\times SO(4,\CC)$. The stabilizer acts on the tangent space with determinant one, so the cover carries an invariant holomorphic $12$-form. Its restriction to the compact real cycle is, suitably scaled, the invariant measure. So $\mathcal L_\omega(z)$ is the integral of a closed holomorphic form, regular off the divisor $Z_z=\{zg-u^2=0\}$, over a compact cycle.

We move the cycle with $z$ so that it avoids $B$ and $Z_z$. For this we find, near each point of $Y$ and each allowed $z_0$, a smooth vector field on $Y\times\{z\}$ lifting $\partial_z$ whose flow preserves both divisors. Off $B$ it exists because $df_\omega\ne0$ on $Z_{z_0}$. Near a point of $B$ with $u\neq0$ take the constant lift. At a point of $B$ whose plane has radical of dimension $b\ge1$, split off a nonsingular block of the Gram matrix and let $\Sigma$ be the Schur complement on the radical. Then $g$ is a unit times $\det\Sigma$, and the entries of the symmetric matrix $\Sigma$ are independent local coordinates: moving the radical $\mathcal R$ by $\mathcal R\to V/W$ changes $\Sigma$ by the symmetrization of an arbitrary pairing, because $V/W\to\mathcal R^*$ is onto. The locus $\Sigma=0$ is a smooth stratum of some dimension $a$. For general $\omega$ the function $u$ vanishes transversally on it. Indeed tangency at a given point is $a+1$ independent linear conditions on $\omega$, and the points form an $a$-dimensional family. So near a point with $u=0$ we may use $\Sigma$ and $y=u/\sqrt{\text{unit}}$ as part of a coordinate system, and the divisors are
\[
 \det\Sigma=0,\qquad z\det\Sigma-y^2=0 .
\]
Scaling $y$ by $\sqrt{z/z_0}$ preserves both. The local vector fields multiply the local equations by smooth functions, and this property survives patching by a partition of unity. As $Y$ is compact the flow exists along the whole path. It carries the cycle along, and integrating over the moved cycle continues $\mathcal L_\omega$.

\emph{One common root.} Let $\omega\in U$ be real and let $h>0$ be the maximum of $f_\omega$ on real planes. It is a root of $\Pi_\omega$. For real $z=h+\epsilon$ the fifth derivative of $\mathcal L_\omega$ is $-120\int(h+\epsilon-f_\omega)^{-6}dW$. Near a maximum point, $h-f_\omega\le C|x|^2$ in a $12$-dimensional chart, so the integral is at least a constant times
\[
 \int_0^{\eta}\frac{r^{11}\,dr}{(\epsilon+Cr^2)^6},
\]
which tends to infinity as $\epsilon\to0$. So $\mathcal L_\omega$, which is holomorphic for $\operatorname{Re}z>h$, does not extend analytically to $h$. If $\omega'\in U$ is complex with the same moments, then $\mathcal L_{\omega'}$ is the same germ at infinity. If $h$ were not a root of $\Pi_{\omega'}$, this germ would continue to a neighbourhood of $h$ along a path in $\operatorname{Re}z>h$ from infinity. This is a contradiction. Hence $\Pi_{\omega'}(h)=0$.

\emph{All roots.} The equations $M_n(\omega)=M_n(\omega')$ in $U\times U$ follow from finitely many of them, since polynomial rings are Noetherian. Let $\mathcal I=\{(\omega,\lambda):\omega\in U,\ \Pi_\omega(\lambda)=0\}$. It is irreducible, as the image of the irreducible variety of pairs of a form and a critical plane, and it is finite over $U$. Let $\mathcal I'\subset\mathcal I$ be the set of $(\omega,\lambda)$ such that $\Pi_{\omega'}(\lambda)=0$ for \emph{every} $\omega'\in U$ with the same moments as $\omega$. It is constructible, because its complement is the image of a constructible set. It contains $(\omega,h)$ for every real $\omega\in U$, so its image in $U$ is Zariski dense, so $\mathcal I'$ has full dimension and is dense in $\mathcal I$. Therefore $\mathcal I\setminus\mathcal I'$ lies over a proper closed subset of $U$. Remove it. Then all $21$ roots of $\Pi_\omega$ are roots of $\Pi_{\omega'}$, and the polynomials, being monic with $21$ simple roots, are equal.

The map from forms to the chosen moments together with the coefficients of $\Pi_\omega$ has an image whose projection to the moments is injective on a dense open subset. In characteristic zero the projection is birational, which proves rationality.
\end{proof}

\section{The polynomial of strengths is a function of the measurements}\label{sec:common}

\begin{theorem}\label{factor}
Each $N_j$, $0\le j\le21$, is a polynomial in the fourteen components of $F$.
\end{theorem}
\begin{proof}
By Theorem~\ref{moments} and Proposition~\ref{descent}, the polynomials $\mathcal P_m$ of \eqref{Pm} are polynomials in $F$. Up to a constant depending only on $n$, the moment $M_n(\omega_M)$ is $\mathcal P_n(M)/\det(M)^n$, by Lemma~\ref{Pbasic}. The determinant is a polynomial in the components of $F$. By Theorem~\ref{period} the elementary symmetric functions of the $\lambda_i$, hence the $e_j$, are rational functions of finitely many moments for $\omega_M$ with $M$ positive and general. They are therefore rational functions of $F(M)$, first on an open set of real matrices and then identically. So $N_j$ is a polynomial, by Proposition~\ref{den}, that is determined by $F$ on a nonempty open set of complex matrices. Apply Proposition~\ref{descent} again.
\end{proof}

Since $N_0=\operatorname{disc}M$ is a polynomial in the spectral measurements, the map
\begin{equation}\label{P}
 \Phi=\mathcal Q\circ F,\qquad \mathcal Q=(N_1/N_0,\dots,N_{21}/N_0),
\end{equation}
is analytic on the part of measurement space where $N_0\neq0$. On general points of $\mathcal X$ it gives the polynomial $\prod_i(x+z_i)$. Equal measurements therefore give equal strengths.

\begin{proposition}\label{rank}
On the set $N_0\ne0$ in measurement space, $\mathcal Q$ is an immersion outside a complex algebraic set of codimension at least two.
\end{proposition}

\begin{calculation}\label{calc:rank}
Fix fourteen symmetric matrices $H_1,\dots,H_{14}$, and for a set $J\subset\{0,\dots,21\}$ of fifteen indices let
\[
 \mathcal A_J=\det\bigl(N_j,\ \partial_{H_1}N_j,\dots,\partial_{H_{14}}N_j\bigr)_{j\in J}.
\]
It is homogeneous of degree $\sum_{j\in J}(42+3j)-14$ in $M$ unless zero. For $J=\{0,\dots,14\}$ and $J=\{0,8,9,\dots,21\}$ these degrees are $931$ and $1225$. The program \path{rank.py} restricts both determinants to a line $M_0+tB$ modulo the prime $268435399$ and finds the degrees $931$ and $1225$ and a greatest common divisor of degree $56$.

To compute the $N_j$ on the line, start from the $21$ explicit critical planes at a diagonal $M_0$ and lift each as a power series in $t$ through degree $107$, using the system $MX=AR$ and its invertible Jacobian. The derivatives of $z$ come from \eqref{dz}, and $\operatorname{disc}M$ is the determinant of the matrix $(\operatorname{tr}M^{i+j})_{0\le i,j\le6}$. Since $N_j$ is a polynomial of degree $42+3j\le105$, by Proposition~\ref{den}, the series determine it. The program also checks that the coefficients beyond these degrees vanish. As in Calculation~\ref{calc:den}, the seed planes lift to the $p$-adic numbers, so these are reductions of characteristic-zero polynomials.
\end{calculation}
\begin{proof}[Proof of Proposition~\ref{rank}]
By Theorem~\ref{factor} and the chain rule,
\[
 \mathcal A_J=\det(\partial_{H_i}F_k)\cdot \mathcal B_J(F),\qquad
 \mathcal B_J=\det\bigl(N_j,\partial_{F_1}N_j,\dots,\partial_{F_{14}}N_j\bigr)_{j\in J}.
\]
The first factor is homogeneous of degree $70-14=56$. The leading coefficients do not vanish modulo $p$, so the degrees are the same over $\QQ$, and the greatest common divisor over $\QQ$ on the line has degree at most $56$. So the $\mathcal A_J$ have no common factor besides $\det(\partial_{H_i}F_k)$, arguing with homogeneous factors as after Calculation~\ref{calc:sec}. Where $N_0\neq0$, the matrix defining $\mathcal B_J$ has full column rank fifteen if and only if $d\mathcal Q$ has rank fourteen on the chosen entries. If $d\mathcal Q$ dropped rank along a hypersurface, then $\mathcal B_J$ would have a common nonconstant factor for the two sets $J$. It would be homogeneous for the weights of $F$, and would pull back to a nonconstant common factor.
\end{proof}

\section{Seven readings that vary freely}\label{sec:seven}

The results of this section and the next concern motions that keep the centered spectrum $d$ fixed.

\begin{proposition}\label{seven}
There is a semialgebraic set $E\subset\{d_1<\dots<d_7,\ \sum d_i=0\}$ of dimension at most $4$ with the following property. If $d\notin E$, there is a nonempty open set of points $(m,s)$, with $m$ as large as we like, at which seven simple real critical planes have distinct values $z$ whose derivatives in the seven directions of $s$ have rank seven.
\end{proposition}

We first study large $m$. Let $M=mI+D$. On a plane with orthonormal basis $X$ and projector $\pi_W=XX^t$,
\begin{equation}\label{large}
 m^{-3}z=\frac{1+m^{-1}\operatorname{tr}(D\pi_W)+O(m^{-2})}{C(X)^2}.
\end{equation}
The planes with $|C(X)|=1$ are the \emph{associative} planes, closed under the product. They form a compact manifold of dimension $8$, the space of pairs $x,y$ of orthonormal vectors modulo the choice of the pair in the plane. The function $C(X)$ is stationary there, and its Hessian is $-1$ times a form of rank $4$. To see this, take $x_1,x_2,x_3=x_1\times x_2$, and move $x_i$ to $x_i+h_i$ with $h_i$ in the orthogonal four-space $W^\perp$. The second-order part of the normalized value is $\sum_{i<j}C(h_i,h_j,x_k)-\frac12\sum|h_i|^2=-\frac12|x_1\times h_1+x_2\times h_2+x_3\times h_3|^2$, up to orientation, since $x_i\times(x_j\times h)=-x_k\times h$ in the cyclic order on $W^\perp$. So the associative planes are a nondegenerate critical manifold.

\begin{lemma}\label{largeM}
Every nondegenerate critical point of $W\mapsto\operatorname{tr}(D\pi_W)$ on the manifold of associative planes, for a given table, continues for large $m$ to a simple critical plane with $m^{-2}(z-m^3)\to\operatorname{tr}(D\pi_W)$. The convergence holds together with derivatives in the table.
\end{lemma}
\begin{proof}
Solve the four equations normal to the critical manifold by the implicit function theorem with parameter $1/m$. The normal coordinates are $O(1/m)$, so they change \eqref{large} only at order $m^{-2}$. Divide the remaining function, minus one, by $1/m$ and apply the implicit function theorem again.
\end{proof}

\begin{lemma}\label{quad}
Let the table be a Fano table in the eigenframe of $D=\operatorname{diag}(d_i)$ with distinct $d_i$. The plane of a line $\ell$ is a critical point of $\operatorname{tr}(D\pi_W)$ on associative planes. For $a\notin\ell$ put $\delta_i=d_{i\oplus a}-d_i$, $i\in\ell$, and
\[
 q_{\ell a}=\delta_i\delta_j+\delta_j\delta_k+\delta_i\delta_k,\qquad \ell=\{i,j,k\}.
\]
The critical point is nondegenerate if $q_{\ell a}\neq0$ for the four $a\notin\ell$. Rotate the table by angles $\theta_a$ in planes of axes with sum $a$, one plane for each $a=1,\dots,7$. Then the critical value has zero derivative at $\theta=0$ and quadratic part $\sum_aB_{\ell a}\theta_a^2$ with $B_{\ell a}=0$ for $a\in\ell$ and $B_{\ell a}=\delta_i\delta_j\delta_k/q_{\ell a}$ for $a\notin\ell$.
\end{lemma}
\begin{proof}
Near the coordinate plane use graph coordinates $h_{i,i\oplus a}$ with $i\in\ell$, $a\notin\ell$. Then $\operatorname{tr}(D\pi_W)$ is its value at the center plus $\sum(d_{i\oplus a}-d_i)h_{i,i\oplus a}^2$ plus higher order terms. By the formula above, the tangent space to the associative planes is given by $x_1\times h_1+x_2\times h_2+x_3\times h_3=0$. Its component along the axis $b\notin\ell$ involves the entries $h_{i,i\oplus b}$ and is one equation $\pm h_i\pm h_j\pm h_k=0$ for $a=b$. So on each of the four blocks we have the form $\sum\delta_ih_i^2$ on the kernel of a signed sum, which is nondegenerate exactly when $q_{\ell a}\neq0$. A rotation with $a\notin\ell$ has exactly one endpoint of its axis pair in $\ell$ and changes the equation to $\pm h_i\pm h_j\pm h_k=\pm\theta_a$ to first order. A rotation with $a\in\ell$ keeps the plane. Since the first derivative of $\operatorname{tr}(D\pi_W)$ on the whole Grassmannian is zero at the center, second-order changes of the constraint do not matter. The minimum-type problem $\sum\delta_ih_i^2$ with $\sum\pm h_i=\theta$ has critical value $\theta^2/\sum\delta_i^{-1}$.
\end{proof}

\begin{calculation}\label{calc:seven}
For a labelling of $d_1,\dots,d_7$ by the nonzero binary triples let
\[
 \rho=\Bigl(\prod_{\ell,\,a\notin\ell}q_{\ell a}\Bigr)^2\,\frac{\det(B_{\ell a})}{\prod_a\prod_{\{i,j\}:\,i\oplus j=a}(d_i-d_j)} .
\]
This is a homogeneous polynomial of degree $98$: each column $a$ of $B$ is divisible by the three differences with sum $a$ up to signs, and each term of the determinant has only seven of the $28$ denominators. The program \path{seven_readings.py} takes three labellings and restricts to a line modulo a prime. It finds degree $98$ for each, and the successive greatest common divisors have degrees $98$, $8$, $0$.
\end{calculation}

\begin{proof}[Proof of Proposition~\ref{seven}]
The polynomial $\rho$ depends only on differences. By the calculation the three polynomials have no common factor in the centered variables. So their common zeros with $d$ simple have codimension at least two, hence real dimension at most $4$. Outside this set choose a labelling with $\rho\ne0$. Then no $q_{\ell a}$ vanishes, since $\rho$ contains the factor $q_{\ell a}$ beyond the single one needed to cancel a denominator, and $\det B\neq0$. The seven critical values have derivatives $2B_{\ell a}\theta_a$ to leading order, of rank seven at $\theta_a=\epsilon$ for small $\epsilon\neq0$. By Lemma~\ref{largeM} the same holds for $z$ when $m$ is large. A map of rank seven is open, so the values are distinct after a small change.
\end{proof}

\section{Where the measurements are critical}\label{sec:angular}

In this section and the next we use Proposition~\ref{local}, which is proved later. Its proof uses nothing from these two sections.

On $\mathcal X$ the functions $\operatorname{tr}M,P_2(D),\dots,P_7(D)$ are local coordinates for $(d,m)$, by the Vandermonde determinant. So $F$ is critical at $(d,m,s)$ exactly when $Q_1(D),\dots,Q_6(D),H(D)$ have dependent derivatives in the directions of $s$. This does not depend on $m$. Since $\sum_id_i^jK_{ii}=Q_j$ and $\sum_iK_{ii}=e_2(D)$, we may replace the $Q_j$ by $K_{11},\dots,K_{66}$.

The table of a spinor $s\in\RR^8$ is $C_{ijk}(s)=\pm s^tR_iR_jR_ks/|s|^2$, with the matrices $R_i$ of Lemma~\ref{zero}. Multiply $K_{ii}$ by $|s|^4$ and $H$ by $|s|^8$ to obtain forms of degree $4$ and $8$. The determinant $\Delta(d,s)$ of the $8\times8$ matrix of gradients in $s$ of $|s|^2$, of these six forms, and of the last one is homogeneous of degree $1+6\cdot3+7=26$ in $s$. Multiplication by powers of $|s|^2$ changes a gradient only by a factor and a multiple of the first row. Hence $F$ is critical at $(d,m,s)$ if and only if $\Delta(d,s)=0$.

\begin{calculation}\label{calc:angular}
For one integer vector $d$ and the prime $10007$, and again for another vector and the prime $20011$, the program \path{factor.py} restricts $\Delta(d,\cdot)$ to several lines in $\mathbb P^7$. All restrictions have degree $26$. The only numbers that are sums of degrees of irreducible factors for every line are $0$ and $26$. One restriction has a simple root in the prime field at a point with $|s|^2\ne0$.
\end{calculation}

\begin{lemma}\label{irr}
As a polynomial in $s$ over an algebraic closure of $\QQ(d)$, $\Delta$ is irreducible.
\end{lemma}
\begin{proof}
A factor of $\Delta(d,\cdot)$ over the prime field restricts to a factor of the same degree on each line, so by the calculation there is no proper factor over that field. If $\Delta(d,\cdot)$ factored over the algebraic closure, its factors would be conjugate. The simple rational root is a smooth rational point of the hypersurface. It lies on one factor, so on all of them, a contradiction. The forms of degree $26$ that are reducible form a closed set, defined over $\ZZ$. So irreducibility for one $d$ modulo one prime implies it for general $d$ in characteristic zero.
\end{proof}

\begin{definition}
A point of $\mathcal X$ is a \emph{good fold} if $F$ is there, in suitable analytic coordinates, $(x_1,\dots,x_{13},u)\mapsto(x_1,\dots,x_{13},u^2)$, $\mathcal Q$ is an immersion at its image, the discriminant $\mathcal D$ of the polynomial $\prod(x+z_i)$, as a function on measurement space, vanishes to first order at the image, and this polynomial has exactly one double root.
\end{definition}

\begin{proposition}\label{folds}
Outside a semialgebraic set of dimension at most $12$, every point of $\mathcal X$ is a regular point of $F$ or a good fold. At a good fold the image of the critical set is locally the smooth hypersurface $\mathcal D=0$.
\end{proposition}
\begin{proof}
Write $\Delta=\Delta_0(d)\Delta_1(d,s)$, where $\Delta_1$ has no factor depending only on $d$. By Lemma~\ref{irr}, $\Delta_1$ is irreducible and every other component of $\Delta=0$ consists of whole fibers over hypersurfaces $\Delta_0(d)=0$.

These other components are small for real points. Let $d\notin E$. Then by Proposition~\ref{seven} there are $m$ and an open set of $s$ on which seven values $z$, which are roots of the polynomial $\mathcal Q(F)$, vary with rank seven. Each value of $F$ allows finitely many such seven-tuples. So $F(d,m,\cdot)$ has an image of dimension seven, and $\Delta(d,\cdot)\neq0$. Thus $\Delta_0$ vanishes only for $d\in E$, and $4+1+7=12$.

Proposition~\ref{local} below provides good folds near a matrix $M_0$. They lie on $\Delta_1=0$ because $\Delta(d,\cdot)$ is not identically zero near them. By that proposition $\mathcal D\circ F$ is near $M_0$ a nonvanishing function times $u_1^2\cdots u_7^2$, and some $u_a$ vanishes at each critical point. So $\mathcal D\circ F$ vanishes on a nonempty open part of the irreducible hypersurface $\Delta_1=0$, and hence on all of it. The other conditions for a good fold are algebraically open on this hypersurface. So they fail only on a proper algebraic subset, of complex dimension at most $12$ and hence of real dimension at most $12$.

Near a good fold the real critical set is smooth of dimension $13$. The components of $\Delta=0$ other than $\Delta_1=0$ have real dimension at most $12$. So near the good fold the critical set lies in $\Delta_1=0$, and its image lies in $\mathcal D=0$. Both are smooth of dimension $13$, so they agree locally.
\end{proof}

\begin{lemma}\label{converse}
Let $x\in\mathcal X$, and suppose that $\mathcal D$ vanishes to first order at $F(x)$ and that the unique double root of the polynomial is not zero. Then $F$ is critical at $x$.
\end{lemma}
\begin{proof}
If $F$ were regular at $x$, we could move the measurements along any analytic line through $F(x)$ by moving $M$ near $x$. Choose the line transverse to $\mathcal D=0$ and general. The double root is real, since it is unique. On one side it splits into two real roots whose derivatives are unbounded, like those of $\pm\sqrt t$. For general nearby points each of these two roots belongs to a single critical plane, which is therefore equal to its complex conjugate and is real. By \eqref{dz} with an orthonormal basis $X$, the derivative of such a $z$ is at most $z|H|\operatorname{tr}(G^{-1})$, which is bounded because $M$ stays positive definite. This is a contradiction.
\end{proof}

\section{Recognizing motions with fixed gaps}\label{sec:tangent}

Let $M$ be general, with reciprocal strengths $z_1,\dots,z_{21}$. Let $\mathcal T\subset\CC^{21}$ be the space of vectors $(d_Hz_i)_i$ for symmetric $H$, and $Z=\operatorname{diag}(z_1,\dots,z_{21})$.

\begin{theorem}\label{tangent}
For general $M$, $\dim\mathcal T=14$, and $\mathcal T\cap Z^{-1}\mathcal T$ is the $8$-dimensional space of vectors $(d_Hz_i)_i$ for which $H$ preserves the centered spectrum of $M$ to first order.
\end{theorem}

Here $v\in Z^{-1}\mathcal T$ means $(z_iv_i)_i\in\mathcal T$. Let $Y$ be the Zariski closure of the set of polynomials of strengths $\prod(x+z_i)$ of general matrices. It is irreducible, and by the theorem its dimension is $14$.

\begin{corollary}\label{gaps}
Let $M(t)$ and $M'(t)$ be analytic families with $M(0)$ and $M'(0)$ general, which have equal polynomials of strengths for all $t$ near $0$. Suppose that the common polynomial at $t=0$ is a smooth point of $Y$. If the centered spectrum of $M(t)$ is constant to first order at $t=0$, so is that of $M'(t)$.
\end{corollary}
\begin{proof}
Let $N(x)=\prod(x+z_i)$ be the common polynomial at $t=0$, and number the critical planes of both matrices by its roots. In a symmetric direction $H$ at $M(0)$ the derivative $\dot N$ has degree at most $20$ and $\dot N(-z_i)=N'(-z_i)\,d_Hz_i$. As the $z_i$ are distinct, $\dot N$ and the vector $(d_Hz_i)_i$ determine each other by a linear isomorphism that depends only on $N$. So the derivatives $\dot N$ form a space of dimension $\dim\mathcal T=14$. It is contained in the tangent space of $Y$ at $N$, which also has dimension $14$ because $N$ is a smooth point. So the two are equal. The same holds at $M'(0)$. Hence $M(0)$ and $M'(0)$ have the same space $\mathcal T$, and also the same matrix $Z$.

The vector $v=(\dot z_i(0))_i$ is the same for both families. By the hypothesis and Theorem~\ref{tangent} at $M(0)$, $v\in\mathcal T\cap Z^{-1}\mathcal T$. By Theorem~\ref{tangent} at $M'(0)$, there is a symmetric $H$ that preserves the centered spectrum of $M'(0)$ to first order and has the vector $v$. So $\dot M'(0)-H$ is in the kernel of the map from symmetric matrices onto $\mathcal T$ at $M'(0)$. This kernel has dimension $28-14=14$ and contains $[M'(0),\mathfrak g_2]$, which has dimension $14$, so they are equal. Directions in $[M'(0),\mathfrak g_2]$ preserve the spectrum. Hence $\dot M'(0)$ preserves the centered spectrum to first order.
\end{proof}

The inclusion of the $8$-dimensional space rests on two identities. For a $7\times7$ matrix $E$ write $\mathcal S(E)=E+E^t$ and $v(E)_i=\sum_{j,k}C_{ijk}E_{jk}$, put $K=K(M)$, $a=\operatorname{tr}M$, $b=\operatorname{tr}M^2$, $f=\operatorname{tr}M^3$, $e=\operatorname{tr}(MK)$, and for $x\in V$
\[
 y=(2a^3-6ab+4f-4e)x+(4b-12a^2)Mx+12aM^2x-4M^3x .
\]

\begin{proposition}\label{ident}
At every simple critical plane,
\begin{align}
 z\,d_Iz&=d_{H_0}z, & H_0&=-\tfrac12M^3+\tfrac a2M^2-\tfrac{a^2-b}{12}M+\tfrac14(MK+KM),\label{id1}\\
 z\,d_{[M,R(x)]}z&=d_{H_x}z,\label{id2}
\end{align}
where
\begin{align*}
 144H_x={}&\mathcal S\bigl(MR(y)-36aM^2R(x)M+36M^3R(x)M-36KR(Mx)M+36KMR(Mx)\\
 &\quad-24KR(x)M^2-36KMR(x)M-48MKR(x)M\bigr)+x^tv(72KM^2-24aKM)\,I .
\end{align*}
\end{proposition}
\begin{proof}
By \eqref{dz} the claims are $z\operatorname{tr}(\Gamma B)=\operatorname{tr}(\Gamma H)$ with $\Gamma=XG^{-1}X^t$. First let $M$ and the plane be real. Choose an orthonormal basis with $G$ diagonal and $c>0$. Complete $x_1,x_2$ to an octonion frame with $x_3=ce_3+se_4$, $x_1=e_1$, $x_2=e_2$, $c^2+s^2=1$, and write $c=(1-t^2)/(1+t^2)$, $s=2t/(1+t^2)$. For $s>0$ let $Y=(A-cX)/s$ and $n=x_1\times Y_1$, where $Y_1$ is the first column. Then $(X,Y,n)$ is an orthonormal frame, and \eqref{stat}, that is $MX=AG/c$, says
\[
 M=\begin{pmatrix}(1-t^2)\,g&2t\,g&0\\2t\,g&*&*\\0&*&*\end{pmatrix},\qquad g=\operatorname{diag}(g_1,g_2,g_3),
\]
with an arbitrary symmetric $4\times4$ block. So the claims become identities between rational functions in $14$ variables: $t$, $g_1,g_2,g_3$ and the ten entries of the block. After multiplication by a power of $1+t^2$ they are polynomial identities. They are verified in Calculation~\ref{calc:tangent}. The case $s=0$ follows by continuity.

There is a nonempty open set of real $M$ for which all $21$ critical planes are real and simple, by Proposition~\ref{local}. There each identity holds for all $21$ values at once. For the polynomial $N(x)=\prod(x+z_i)$ this says that $\partial_{H_0}N+x\,\partial_IN$ vanishes at all $x=-z_i$, so its remainder modulo $N$ is zero. This is an identity between rational functions of $M$, so it holds generally, and likewise for \eqref{id2}.
\end{proof}

\begin{calculation}\label{calc:tangent}
The program \path{tangent_identities.py} checks the two identities in the ring of polynomials with integer coefficients in the $14$ variables. Identity \eqref{id2} is linear in $x$ and is checked for the seven basis vectors. The program also checks the frame and its $35$ table entries.

The program \path{tangent_rank.py} uses the data of Calculation~\ref{calc:rank} at one point of the line, modulo $268435399$. The coefficient vectors of $N$ and of $\partial_{H_1}N,\dots,\partial_{H_{14}}N$ have rank $15$. Together with the coefficient vectors of $x$ times these polynomials they have rank $22$. The polynomial $N$ has $21$ distinct nonzero roots there.
\end{calculation}

\begin{proof}[Proof of Theorem~\ref{tangent}]
The vector of values of $\partial_HN$ at the roots $x=-z_i$, divided by $N'(-z_i)$, is $(d_Hz_i)_i$. Evaluation at the roots maps polynomials of degree at most $22$ onto $\CC^{21}$ with kernel spanned by $N$ and $xN$. By the calculation, $\dim\mathcal T\ge14$ and $\dim(\mathcal T+Z\mathcal T)\geq20$ at a general point. Also $\dim\mathcal T\le14$, because $F$ has $14$ components and the $z_i$ depend on $F$. So $\dim(\mathcal T\cap Z^{-1}\mathcal T)=\dim(Z\mathcal T\cap\mathcal T)\le8$.

Conversely $I$ and $[M,R(x)]$ preserve the centered spectrum, and by Proposition~\ref{ident} their vectors lie in $\mathcal T\cap Z^{-1}\mathcal T$. The symmetric matrices preserving the centered spectrum are $\CC I+[M,\mathfrak{so}(7)]$, and $[M,\mathfrak g_2]$ acts trivially on all $z_i$. The map from symmetric matrices, of dimension $28$, onto $\mathcal T$ has kernel exactly $[M,\mathfrak g_2]$, of dimension $14$. So $I$ and the $[M,R(x)]$ give an $8$-dimensional space.
\end{proof}

\section{A neighborhood where all competitors can be found}\label{sec:control}

We now look at one form for which everything can be seen. Let $M_0=\operatorname{diag}(m_i)$ with
\[
 (m_1,\dots,m_7)=(10000,\,10099,\,10202,\,10501,\,10608,\,10696,\,10802)
\]
and the Fano table, and let $\omega_0=\omega_{M_0}$. We also write $M_0$ for the point of $\mathcal X$. The seven coordinate planes $W_\ell$ and the mixed planes $W_{a,\pm}$ were described before \eqref{mixedz}.

\begin{calculation}\label{calc:control}
The program \path{control.py} checks over $\QQ$ that the squares $t_k^2$ of the slopes of the mixed planes at $M_0$ are positive, and that the seven values $m_im_jm_k$ and the seven values \eqref{mixedz} are fourteen different positive numbers. It checks modulo a prime that the $21$ planes are distinct and that the system $MX=AR$ has invertible Jacobian at each.
\end{calculation}

So at $M_0$ there are $21$ simple critical planes, all real. By Theorem~\ref{count} there are no others. (If $10000$ is subtracted from each $m_i$ and $1000$ is added, the program finds $21$ simple planes of which one pair $W_{a,\pm}$ is not real. This gives an open set of forms with only $19$ real critical planes.)

\begin{proposition}\label{local}
Near $M_0$ there are analytic coordinates $(b,u)\in\RR^7\times\RR^7$ on $\mathcal X$, with $u=0$ at $M_0$, and analytic coordinates $(b,r)$ on measurement space such that
\[
 F(b,u)=(b,\;u_1^2,\dots,u_7^2).
\]
The map $\mathcal Q$ is an immersion near $F(M_0)$, and $\mathcal D$ is a nonvanishing function times $r_1\cdots r_7$. Points where exactly one $u_a$ vanishes are good folds. In a neighborhood of $M_0$ all $21$ critical planes are real and simple.
\end{proposition}
\begin{proof}
The last statement follows from the implicit function theorem. Put
\[
 b_\ell=z(W_\ell),\qquad u_a=z(W_{a,+})-z(W_{a,-}),
\]
continued analytically to a neighborhood. Consider first the diagonal matrices with the Fano table. There $b_\ell=m_im_jm_k$, and $u_a=0$. The logarithms of the $b_\ell$ depend on the $\log m_i$ through the incidence matrix of the Fano plane, which is invertible.

Next rotate the table. Choose for each $a$ one pair of axes $i,j$ with $i\oplus j=a$, and let $\theta_a$ be the angle in this plane. By Section~\ref{sec:setup} the $\theta_a$ are coordinates for $s$. The first-order change of $M$ relative to the table is a symmetric matrix $H$ with the single nonzero entry $H_{ij}=\pm(m_i-m_j)\theta_a$. For $W_\ell$ the matrix $XG^{-1}X^t$ in \eqref{dz} is diagonal, so the derivative of $b_\ell$ is zero. For $W_{a',\pm}$ its off-diagonal entries are $\pm t_k/G_{kk}$ at the positions of the three axis pairs with sum $a'$. So $\partial u_{a'}/\partial\theta_a$ is zero for $a'\ne a$ and nonzero for $a'=a$. Hence $(b,u)$ are coordinates.

Each character $\chi:\mathbb F_2^3\to\{\pm1\}$ gives the sign change $u_i\to\chi(i)u_i$ of the axes. It preserves the Fano table and the diagonal matrices, and takes $\theta_a$ to $\chi(a)\theta_a$ to first order. As $F$ is invariant, its first derivatives in the $\theta_a$ vanish at $M_0$, and so do its second derivatives in $\theta_a,\theta_{a'}$ for $a\ne a'$.

The fourteen values at $M_0$ are distinct, so the polynomial $\prod(x+z_i)$ splits near it into seven linear factors and seven quadratic ones, with coefficients analytic in the coefficients of the polynomial. Therefore $b_\ell$ and $r_a=u_a^2$ are analytic functions of $\mathcal Q$, and through $\mathcal Q$ they are analytic functions $\hat b,\hat r$ near $F(M_0)$. The image under $dF$ of the diagonal directions is a seven-dimensional space $T_1$, on which $d\hat b$ is invertible and $d\hat r=0$, because $r=0$ on diagonal matrices. Let $f_a$ be the second derivative of $F$ in $\theta_a$. Since the first derivatives vanish, $d\hat r_{a'}(f_a)$ is the second derivative of $u_{a'}^2$, which is zero for $a'\neq a$ and nonzero for $a'=a$. So $d(\hat b,\hat r)$ has rank fourteen. This gives the coordinates on measurement space and the formula for $F$. Since $\hat b,\hat r$ are functions of $\mathcal Q$, the map $\mathcal Q$ is an immersion. The discriminant is the product of $(z_i-z_j)^2$, which gives the statement about $\mathcal D$. The one about folds follows from the definition.
\end{proof}

\subsection*{Two facts about critical planes}
In the rest of this section $\eta$ is a real three-form on a Euclidean space. Critical planes of nonzero height are oriented so that the height $h$ is positive, and $p_W$ is the unit Plücker vector. For $u,v$ let $\eta(u,v,\cdot)$ also denote the dual vector. If $(u,v,w)$ is an oriented orthonormal basis of a critical plane $W$ of height $h$, then
\begin{equation}\label{closed}
 \eta(u,v,\cdot)=h\,w .
\end{equation}
This is the statement that replacing $w$ by a vector orthogonal to $W$ gives zero. So two different critical planes of positive height do not have a two-plane in common. If two critical planes with different positive heights have a common unit vector $x$, then their remaining two-planes are orthogonal to each other, because by \eqref{closed} they lie in eigenspaces of the square of the skew matrix of $\eta(x,\cdot,\cdot)$ for different eigenvalues $-h^2$. In this case $\ip{p_W}{p_{W'}}=0$.

\begin{lemma}\label{six}
A three-form on Euclidean $\RR^6$ has at most six different positive critical heights.
\end{lemma}
\begin{proof}
The group $SU(4)$ acts on $\CC^6=\Lambda^2\CC^4$ through $SO(6)$, and $\Lambda^3\CC^6=\operatorname{Sym}^2\CC^4\oplus\operatorname{Sym}^2(\CC^4)^*$, the two summands being conjugate on real forms. The subgroup $SO(4)$ of real matrices fixes an oriented real three-plane, the self-dual forms. The component of its Plücker vector in $\operatorname{Sym}^2\CC^4$ is invariant under $SO(4)$, hence a multiple of the identity, and not zero, since otherwise the conjugate component would vanish too. So for a fixed complex symmetric matrix $B$ depending on $\eta$, the height of the image of this plane under $U\in SU(4)$ is $\operatorname{Re}\operatorname{tr}(U^tBU)$.

At a critical point, varying $U$ to $Ue^{\mathrm i\epsilon S}$ with $S$ real, symmetric and traceless gives $\operatorname{Im}(U^tBU)=sI$ with a real number $s$. After a rotation in $SO(4)$, $U^tBU=\operatorname{diag}(z_1,\dots,z_4)$, $z_i=r_i+\mathrm is$. The $|z_i|$ are the singular values $\beta_i$ of $B$, $\prod z_i=\det B$, and the height is $\sum r_i$. If some $\beta_i=0$ then $s=0$ and the heights are among the at most eight numbers $\sum\pm\beta_i$, of which at most four are positive.

Let all $\beta_i>0$. With $x=2\mathrm is$ we have
\begin{equation}\label{curves}
 z_i^2-xz_i-\beta_i^2=0,\qquad i=1,\dots,4 .
\end{equation}
These equations define a curve with $16$ branches over the $x$-line, unramified at $x=\infty$. There $z_i\sim x$ or $z_i\sim-\beta_i^2/x$. Consider the smooth compact models of its components. The function $p=\prod z_i$ has no finite poles, and on a branch with $k$ large roots it has a pole of order $\max(0,2k-4)$ at infinity. So it has $4\cdot2+4=12$ poles. On the components where $p$ is not constant, $p=\det B$ has at most $12$ solutions. On a component where $p$ is constant, all branches at infinity have $k=2$. By \eqref{curves}, $z_i'=z_i/(2z_i-x)$, so the function $\mathsf h=\sum z_i-2x$ has derivative
\[
 \sum_i\Bigl(\frac{z_i}{2z_i-x}-\frac12\Bigr)=\frac x2\sum_i\frac1{2z_i-x}=\frac x2\,\frac{p'}p=0,
\]
and it tends to $0$ at infinity. So $\mathsf h=0$ there. At critical points $\mathsf h=\sum r_i$ is the height. Thus there are at most $12$ nonzero heights of oriented planes, and these come in pairs $\pm h$.
\end{proof}

\begin{lemma}\label{rel}
Let five or six different critical planes $W_i$ of a three-form on $\RR^7$ have positive heights with at least five different values. If $\sum c_ip_{W_i}=0$ with all $c_i\neq0$, the planes lie in a common hyperplane.
\end{lemma}
\begin{proof}
Suppose that they span $\RR^7$. Two of them have zero intersection. Otherwise take a plane $W_k$ whose height occurs once. It meets all others in lines, so the scalar product of the relation with $p_{W_k}$ gives $c_k=0$. Let $x\ne0$ be orthogonal to these two planes. Contracting the relation with $x$ gives a relation $\sum c_i\alpha_i=0$ between the nonzero contractions. There are $r\le4$ of them, and $r\ge1$, as not all planes are orthogonal to $x$. Here $\alpha_i$ is a decomposable bivector of a two-plane in $W_i$, and these two-planes are all different. Let $H$ be their span. Writing $c_i\alpha_i=u_i\wedge v_i$, the relation says that the matrix with columns $u_1,v_1,\dots,u_r,v_r$ has a row space that is isotropic for the standard symplectic form on $\RR^{2r}$. Hence $\dim H\le r$.

Consider the function $|\eta(\beta)|^2/|\beta|^2$ on decomposable bivectors $\beta=u\wedge v$, $\eta(\beta)=\eta(u,v,\cdot)$. By \eqref{closed}, each bivector of a two-plane in a critical plane of height $h$ is a critical point with value $h^2$. The critical points are the common zeros, among decomposable bivectors, of the quadratic forms $\ip{\eta(\beta)}{\eta(L\beta)}$, where $L$ runs over the infinitesimal rotations. Suppose three different $\alpha_i$ were collinear in projective space. All these quadratic forms, and those defining decomposability, would vanish on the line. So the function would be constant on the real line, and three heights would be equal, which is excluded. Therefore $r\ge4$.

So $r=4$ and there are six planes, $W_1,\dots,W_4$ and the two disjoint ones $W_5,W_6$. Contract the relation with two covectors that vanish on $H$. The first four terms give zero. The other two give vectors in $W_5$ and in $W_6$, so both are zero. Hence $W_5$ and $W_6$ have images of dimension at most one in $\RR^7/H$, so each meets $H$ in dimension at least two, and $\dim H=4$. Let $\alpha_5,\alpha_6$ be bivectors of $W_5\cap H$, $W_6\cap H$ and write $p_{W_i}=\alpha_i\wedge y_i$ for all $i$. Modulo $\Lambda^3H$ the relation is
\[
 \sum_ic_i\,\alpha_i\otimes\bar y_i=0\quad\text{in }\Lambda^2H\otimes(\RR^7/H).
\]
The $\bar y_i$ span $\RR^7/H$, of dimension three, so the $\alpha_i$ span a space of dimension at most three. They are six different points, no three collinear, so they span a projective plane. On it the condition $\beta\wedge\beta=0$ defines a conic, which is proper since $\alpha_5\wedge\alpha_6\ne0$. It is smooth, as otherwise three of the six points would be collinear. The quadratic forms above vanish at six points of a smooth conic, hence on the whole conic. Its real points are connected, and the function is constant on them. Then all heights are equal, a contradiction.
\end{proof}

\subsection*{Competitors converge}

\begin{lemma}\label{compact}
For $0<h_1\le h_2$ the matrices $M$ for which $\omega_M$ has all real critical heights in $[h_1,h_2]$ lie in a compact set of positive definite matrices.
\end{lemma}
\begin{proof}
Let $\eta=\omega_M$. For orthonormal $u,v$ the vector $\eta(u,v,\cdot)$ is not zero, as this holds for $C$. At a maximum or minimum of its length $h$, let $w$ be its direction. Moving $u$ to a vector $n$ orthogonal to $u,v,w$ gives $2h\,\eta(n,v,w)=0$, and similarly for $v$, while $\eta(u,v,n)=h\ip wn=0$. So the span of $u,v,w$ is a critical plane of height $h$. Therefore $h_1\le|\eta(u,v,\cdot)|\le h_2$ for all orthonormal $u,v$. For a unit eigenvector $u_i$ of $M$, the skew matrix of $\eta(u_i,\cdot,\cdot)$ on $u_i^\perp$ has block sizes in $[h_1,h_2]$, so its Pfaffian has absolute value in $[h_1^3,h_2^3]$. This Pfaffian is $\pm m_i^{-1}\det(M)^{-1/2}$, since the skew matrix $C(u_i,\cdot,\cdot)$ on $u_i^\perp$ is orthogonal. The product over $i$ bounds $\det M$ from both sides, and then each $m_i$ is bounded from both sides.
\end{proof}

\begin{proposition}\label{confine}
Let $M_n\to M_0$ in $\mathcal X$ be general and let $M_n'$ be general positive matrices with $\Phi(M_n')=\Phi(M_n)$. Suppose that $\Phi(M_n)$ is a smooth point of the closure $Y$ of the image of $\Phi$ and that $\Phi$ has rank $14$ at $M_n$ and $M'_n$. Then a subsequence of the $M_n'$ converges, and the limit is equivalent to $M_0$.
\end{proposition}
\begin{proof}
For large $n$ the polynomial has $21$ different positive roots. Each belongs to one critical plane of $M_n'$, which is then equal to its complex conjugate. So all critical planes of both forms are real. Label those of $M_n'$ by the labels $\ell$, $(a,\pm)$ of the corresponding planes of $M_n$.

Let $p_i,p'_i$ be the unit Plücker vectors. Along a family of forms $\omega$, the derivative of the height $h_i$ is $\dot\omega(p_i)$, since the plane is critical. So $\sum c_ip_i=0$ if and only if $\sum c_i\,dh_i=0$ on all variations. Both images of $d\Phi$ are the tangent space of $Y$ at the same smooth point. Hence the $p_i$ and the $p_i'$ satisfy the same linear relations.

At $M_0$, in the Euclidean frame, $W_{a,\pm}$ is spanned by three orthogonal vectors $f_k^\pm=e_{b_k}\pm t_k'e_{b_k'}$ with $t_k'\neq0$ and $b_k'=b_k\oplus a$. For $S\subset\{1,2,3\}$ let $e_S$ be the wedge product, in the order $k=1,2,3$, of the vectors $e_{b_k'}$ for $k\in S$ and $e_{b_k}$ for $k\notin S$. Then
\[
 f_1^\pm\wedge f_2^\pm\wedge f_3^\pm=\sum_S(\pm1)^{|S|}\Bigl(\prod_{k\in S}t_k'\Bigr)e_S .
\]
Since $b_1\oplus b_2\oplus b_3=0$, the index sum of $e_S$ is $0$ if $|S|$ is even and $a$ if $|S|$ is odd. So the four $S$ with $|S|$ even give four different lines. They do not contain $a$, because $a$ is in none of the three pairs, and there are only four such lines. The $S$ with $|S|$ odd give triples that are not lines, and $\omega_0$ vanishes on them. Therefore $\omega_0(f_1^\pm,f_2^\pm,f_3^\pm)$ is the same number for both signs, and it is not zero. Let $\varepsilon$ be its sign. The Gram determinant of the $f_k^\pm$ is $\nu=\prod_k(1+t_k'^2)$ for both signs. As $p_{a,\pm}$ is oriented so that the height is positive, $p_{a,\pm}=\varepsilon\nu^{-1/2}f_1^\pm\wedge f_2^\pm\wedge f_3^\pm$ with the same $\varepsilon$. In the sum the terms with $|S|$ odd cancel and those with $|S|$ even double. Since $p_\ell$ is $e_S$ up to sign for the line $\ell$ of $S$,
\begin{equation}\label{relation}
 p_{a,+}+p_{a,-}=\sum_{\ell\not\ni a}c_{a\ell}\,p_\ell,\qquad c_{a\ell}\ne0 .
\end{equation}
In the differences $p_{a,+}-p_{a,-}$ the terms with $|S|$ odd remain. So they are nonzero and supported on triples with index sum $a$. So the $21$ vectors have rank $14$, the same as for $M_n$. Therefore the relations \eqref{relation} are limits of relations among the $p_i$ for $M_n$, and so of relations among the $p_i'$.

By Lemma~\ref{compact} we may pass to a limit $M'_n\to M'$, with form $\eta=\omega_{M'}$, such that the $p_i'$ converge to unit Plücker vectors of critical planes $W_i'$ of $\eta$. Their heights are those of $\omega_0$ and \eqref{relation} holds for them. If $W_{a,+}'$ and $W_{a,-}'$ coincide, they have the same orientation, and the two terms on the left add to $2p'_{a,+}$. So we have a relation with nonzero coefficients among five or six different planes with five different heights. By Lemma~\ref{rel} the planes $W'_{a,\pm}$ and $W'_\ell$, $\ell\not\ni a$, lie in a hyperplane $H_a$.

If $H_a=H_b$ for $a\neq b$, this hyperplane contains all $W'_\ell$ except possibly the one for the line through $a$ and $b$, and also $W'_{a,+},W'_{b,+}$. These are critical for the restriction of $\eta$, and have eight different heights, contrary to Lemma~\ref{six}. So the $H_a$ are distinct. Two lines $\ell,\ell'$ both avoid two axes $a,b$. So $W_\ell'$ and $W_{\ell'}'$ lie in the five-dimensional space $H_a\cap H_b$ and meet, in a line, and their remaining two-planes are orthogonal. Hence the orthogonal projections onto the seven $W'_\ell$ commute. In a common orthonormal eigenbasis each $W'_\ell$ is spanned by three basis vectors, and any two of these triples have exactly one element in common.

Let $r_i$ be the number of triples containing the $i$-th basis vector. Then $\sum r_i=21$ and $\sum r_i(r_i-1)=42$, so $\sum r_i^2=63$ and all $r_i=3$. The $21$ pairs in the triples are all different, so each pair of basis vectors is in exactly one triple. The four triples with $\ell\not\ni a$ span at most a hyperplane, so they avoid a basis vector $\sigma(a)$. As only four triples avoid $\sigma(a)$, those with $\ell\ni a$ contain it. So $\sigma$ is a bijection and we may number the basis so that the triple of $W'_\ell$ is $\ell$.

By \eqref{closed}, $\eta$ vanishes on triples of basis vectors that are not lines, and its value on each line $\ell$ is $\pm$ the height of $W_\ell$. So $\eta$ and $\omega_0$ have the same coefficients up to signs $v_\ell$. For a unit vector $x$ let $\operatorname{pf}(x)$ be the Pfaffian of $\eta(x,\cdot,\cdot)$ on the oriented space $x^\perp$. It does not vanish, so its sign is the same for all $x$. At the basis vector $e_i$ it is the product of the three coefficients of the lines through $i$ times a sign that depends only on $i$. The same holds for $\omega_0$. So $\prod_{\ell\ni i}v_\ell$ does not depend on $i$. Changing $\eta$ to $-\eta$, which is equivalent to it, we may assume that these products are $1$. Regard $v$ as a vector in $\mathbb F_2^7$. It is orthogonal to the seven vectors $(\mathbf 1_{i\in\ell})_\ell$. These span the Hamming code of dimension four, which contains its orthogonal complement. So $v$ is a sum of such vectors, which means that sign changes of the axes remove all signs. Hence $\eta$ is equivalent to $\omega_0$.
\end{proof}

\begin{corollary}\label{start}
Let $x\in\mathcal X$ be a point near $M_0$ satisfying the conditions on $M_n$ in Proposition~\ref{confine}, such that all points $x'\in\mathcal X$ with $\Phi(x')=\Phi(x)$ satisfy the conditions on $M_n'$, no $u_a$ vanishes at $x$, and $x$ is close enough to $M_0$. Then there are exactly $1024$ such points $x'$, and all have $F(x')=F(x)$.
\end{corollary}
\begin{proof}
Take a small neighborhood $U$ of $M_0$ on which Proposition~\ref{local} holds and which is a box $|b_\ell-b_\ell(M_0)|<\epsilon$, $|u_a|<\epsilon$ in its coordinates. It is stable under the eight characters, since these fix the $b_\ell$ and take $u_a$ to $\pm u_a$. We also take it disjoint from its images under the other elements of the group of $64$ sign changes, whose stabilizer at $M_0$ consists of the characters. By Proposition~\ref{confine}, if $x$ is close enough to $M_0$, every $x'$ lies in one of the $8$ images of $U$. For $x'\in U$ the numbers $b$ and $r$ are determined by $\Phi(x')$. So $F(x')=F(x)$, and there are $2^7$ choices of the signs of the $u_a$. All of them occur near $M_0$, and they satisfy $\Phi(x')=\Phi(x)$. The total is $8\cdot128=1024$.
\end{proof}

\section{From one neighborhood to all general forms}\label{sec:transport}

We show that the count of Corollary~\ref{start} holds at every general point of $\mathcal X$. All sets in this section are semialgebraic, and dimensions are real.

\subsection*{General points}
Recall that $\Phi=\mathcal Q\circ F$ is analytic on all of $\mathcal X$. Let $Y$ be the Zariski closure of its image, an irreducible variety of dimension $14$. As $\Phi$ gives the coefficients of the polynomial of strengths, this is the variety $Y$ of Corollary~\ref{gaps}. Let $\mathcal X_1\subset\mathcal X$ be the set of points where $M$ is general in the sense of Section~\ref{sec:setup} and of Theorem~\ref{tangent}, $\Phi$ has rank $14$ and the group of sign changes acts freely. Its complement has dimension at most $13$. Call $x\in\mathcal X$ \emph{good} if
\begin{enumerate}
\item every $x'\in\mathcal X$ with $\Phi(x')=\Phi(x)$, including $x$ itself, lies in $\mathcal X_1$,
\item $\Phi(x)$ is a smooth point of $Y$,
\item no positive matrix with a repeated eigenvalue has $21$ simple critical planes with distinct values $z$ and the same polynomial of strengths as $x$.
\end{enumerate}
The points that are not good form a set of dimension at most $13$. For (1), the image under $\Phi$ of the complement of $\mathcal X_1$ has dimension at most $13$, and $\Phi$ has finite fibers on $\mathcal X_1$, where it is an immersion. (A semialgebraic set that is discrete is finite.) For (3), classes of positive matrices with a repeated eigenvalue form a set of dimension at most $12$. They are given by the eigenvalues and a table in $\mathbb{RP}^7$, where tables that differ by a rotation inside an eigenspace give the same class. If just two eigenvalues are equal, these rotations have one-dimensional orbits, as shown in the proof of Proposition~\ref{repeat}, and the dimension is $6+6$. Otherwise it is at most $5+7$. For every good $x$ the set of \emph{competitors}
\[
 \mathcal N(x)=\{x'\in\mathcal X:\ \Phi(x')=\Phi(x)\}
\]
is finite, and its members are good.

\subsection*{A set of codimension two}
Let $\mathcal B\subset\mathcal X$ be the closure of the union of the following sets.
\begin{itemize}
\item[$\mathcal B_1$:] limits of good points for which some $z$ tends to $0$. This set is closed, by a diagonal sequence.
\item[$\mathcal B_2$:] points that are neither regular points of $F$ nor good folds, and points $x$ such that $\mathcal Q$ is not an immersion at $F(x)$.
\item[$\mathcal B_3$:] points $x$ with $\Phi(x)=\Phi(x')$ for some $x'\in\mathcal B_1\cup\mathcal B_2$.
\end{itemize}
Then $\dim\mathcal B\le12$. For $\mathcal B_1$ this is Lemma~\ref{zero}, and for the first part of $\mathcal B_2$ Proposition~\ref{folds}. By Proposition~\ref{rank} the measurements where $\mathcal Q$ is not an immersion form a set of dimension at most $12$, and $F$ has finite fibers on regular points and good folds. Outside $\mathcal B_2$ the map $\Phi$ has locally finite fibers, and $\Phi(\mathcal B_1\cup\mathcal B_2)$ has dimension at most $12$. This gives the bound for $\mathcal B_3$.

\begin{lemma}\label{cross}
Let $x_*\in\mathcal X\setminus\mathcal B$, let $x_n\to x_*$ be good points and $x_n'\in\mathcal N(x_n)$. Then the matrices of a subsequence of $x_n'$, in suitable frames, converge to a positive matrix, and the tables converge. If $x_n'\to x_*'\in\mathcal X$, there are neighborhoods $U$ of $x_*$ and arbitrarily small $U'$ of $x_*'$ such that for all good $x\in U$ the set $\mathcal N(x)\cap U'$ has one element if $F$ is regular at $x_*'$ and two elements if it is not, and $F$ is constant on it. If $x_{**}'\in\mathcal X$ is another such limit, then the values of $F$ on $\mathcal N(x)$ near $x'_*$ and near $x'_{**}$ are equal if $F(x'_*)=F(x'_{**})$ and different otherwise, for $U,U'$ small.
\end{lemma}
\begin{proof}
Since $x_*\notin\mathcal B_1$ and by Proposition~\ref{den}, the strengths of $x_n$ stay in a compact subset of $(0,\infty)$ in absolute value. The real critical heights of $x_n'$ are among them, so Lemma~\ref{compact} gives the first statement.

By continuity $\Phi(x_*')=\Phi(x_*)$. So $x_*'\notin\mathcal B_1\cup\mathcal B_2$, since $x_*\notin\mathcal B_3$. Put $y=F(x_*)$, $y'=F(x_*')$. The map $\mathcal Q$ embeds neighborhoods of $y$ and $y'$ as analytic submanifolds $S,S'$ of dimension $14$ through the same point. They are contained in $Y$, since the equations of $Y$ pull back under $\mathcal Q$ to rational functions that vanish on the open subset $F(\mathcal X_1)$ of measurement space. For large $n$ the point $\Phi(x_n)=\Phi(x_n')$ is a smooth point of $Y$, and $S$ and $S'$ both contain a neighborhood of it in $Y$. So $S$ and $S'$ have a nonempty open set in common. Here we may take $S$ connected and contained in an open set where $S'$ is closed and given by analytic equations. These equations vanish on an open subset of $S$ and hence on $S$. So $S=S'$ near the point, and there is an analytic isomorphism $\psi$ from a neighborhood of $y$ to one of $y'$ with $\mathcal Q\circ\psi=\mathcal Q$. For $x$ near $x_*$ and $x'$ near $x_*'$,
\begin{equation}\label{match}
 \Phi(x')=\Phi(x)\iff F(x')=\psi(F(x)) .
\end{equation}
In particular $F$ is constant on $\mathcal N(x)\cap U'$.

If $F$ is regular at $x_*'$, then \eqref{match} has exactly one solution $x'$ near $x_*'$. Suppose $F$ has a good fold at $x_*'$. Then $\mathcal D$ vanishes to first order at $y'$, and so at $y$, as $\mathcal D$ is a function of $\mathcal Q$. The double root is not zero, because $x_*\notin\mathcal B_1$: the roots at $x_*$ are limits of the roots at good points. By Lemma~\ref{converse}, $F$ is critical at $x_*$, so $x_*$ is a good fold. By Proposition~\ref{folds} the images under $F$ of small neighborhoods of $x_*$ and $x_*'$ are, near $y$ and $y'$, the closed sides of $\mathcal D=0$ on which $\mathcal D$ has a certain sign. The signs agree, since $\psi F(x_n)=F(x_n')$ and $\mathcal D\ne0$ at good points. So for every good $x$ near $x_*$ the point $\psi(F(x))$ has exactly two preimages near $x_*'$.

For the last statement, if $F(x'_*)=F(x'_{**})=y'$ then both values of $F$ are the point near $y'$ that $\mathcal Q$ maps to $\Phi(x)$. Otherwise they lie in disjoint neighborhoods.
\end{proof}

\begin{corollary}\label{constant}
Let $x_*\in\mathcal X\setminus\mathcal B$, and suppose that no limit of competitors $x_n'\in\mathcal N(x_n)$ of good points $x_n\to x_*$ has a repeated eigenvalue. Then the numbers $|\mathcal N(x)|$ and $|F(\mathcal N(x))|$ are the same for all good $x$ near $x_*$.
\end{corollary}
\begin{proof}
By the hypothesis and Lemma~\ref{cross} the limits form a compact subset of $\mathcal X$, and each is isolated in the fiber of $\Phi$. So there are finitely many. For good $x$ near $x_*$ all competitors are close to one of the limits, since otherwise there would be another limit. Lemma~\ref{cross} counts them.
\end{proof}

\subsection*{Competitors along motions with fixed gaps}
Let $\mathcal C$ be the space of centered spectra and for $d\in\mathcal C$ let $\mathcal X_d\cong(-d_1,\infty)\times\mathbb{RP}^7$ be the set of points with centered spectrum $d$. It is connected of dimension $8$. Let
\[
 \mathcal G=\{(d,d'):\ \text{there are good }x\in\mathcal X_d\text{ and }x'\in\mathcal N(x)\cap\mathcal X_{d'}\}.
\]
Near a good $x$ with competitor $x'$ the relation $\Phi(x')=\Phi(x)$ is the graph of an analytic isomorphism $x\mapsto x'$, because $\Phi$ maps neighborhoods of both isomorphically onto neighborhoods of the same smooth point of $Y$. The hypotheses of Corollary~\ref{gaps} hold at every such pair, since $x$ and $x'$ lie in $\mathcal X_1$ and $\Phi(x)$ is a smooth point of $Y$. So $d'$ is constant when $x$ moves with fixed $d$. So the map from the $14$-dimensional set of pairs $(x,x')$ to $\mathcal G$ has rank $6$, and $\dim\mathcal G\le6$.

Choose a dense open set $\mathcal C_0\subset\mathcal C$, with complement of dimension at most $5$, such that for $d\in\mathcal C_0$ the set $\mathcal G_d=\{d':(d,d')\in\mathcal G\}$ is finite, $\dim(\mathcal B\cap\mathcal X_d)\le6$, and the good points are dense in $\mathcal X_d$. This is possible because $\dim\mathcal B\leq12$ and the points that are not good have dimension at most $13$.

\begin{lemma}\label{leaf}
Let $d\in\mathcal C_0$ and $d'\in\mathcal G_d$. Every good $x\in\mathcal X_d\setminus\mathcal B$ has a competitor with centered spectrum $d'$.
\end{lemma}
\begin{proof}
Let $A$ be the set of good points of $\mathcal X_d\setminus\mathcal B$ having such a competitor. It is not empty: $d'$ occurs at some good point of $\mathcal X_d$, hence at all nearby ones, since $d'$ is locally constant, and $\mathcal B\cap\mathcal X_d$ is nowhere dense. Let $x_*\in\mathcal X_d\setminus\mathcal B$ be a limit of points $x_n\in A$, with competitors $x_n'\in\mathcal X_{d'}$. By Lemma~\ref{cross} a subsequence of $x_n'$ converges. The limit has centered spectrum $d'$, so it lies in $\mathcal X$. Again by Lemma~\ref{cross}, every good $x\in\mathcal X_d$ near $x_*$ has a competitor near the limit. Its centered spectrum is close to $d'$ and belongs to the finite set $\mathcal G_d$, so it is $d'$. Thus the closure of $A$ in $\mathcal X_d\setminus\mathcal B$ is open, and it contains no good point outside $A$. Since $\mathcal X_d\setminus\mathcal B$ is connected, the closure is everything.
\end{proof}

\subsection*{Repeated eigenvalues do not appear}
\begin{proposition}\label{repeat}
There is a set $E'\subset\mathcal C$ of dimension at most $4$ such that the following holds for $d_*\notin E'$. If $(d_n,d_n')\in\mathcal G$ with $d_n\in\mathcal C_0$, $d_n\to d_*$ and $d_n'\to d_*'$, then $d_*'$ has no repeated entries.
\end{proposition}
\begin{proof}
Let $E'$ be the union of the set $E$ of Proposition~\ref{seven} and the set of $d$ for which $\mathcal B_1\cap\mathcal X_d$ has dimension $8$. As $\dim\mathcal B_1\le12$, the latter has dimension at most $4$. The set $\mathcal B_1$ is closed in $\mathcal X$. Indeed, let $x_n\in\mathcal B_1$ converge to $x\in\mathcal X$. By definition there is for each $n$ a good point $y_n$ at distance less than $1/n$ from $x_n$ at which some $z$ has absolute value less than $1/n$. Then $y_n\to x$, and one of these $z$ tends to $0$ along a subsequence, so $x\in\mathcal B_1$. Hence for $d\notin E'$ the complement of $\mathcal B_1$ in $\mathcal X_d$ is open and dense. Let $d_*\notin E'$ and suppose that $d_*'$ has repeated entries.

By Proposition~\ref{seven} there is a nonempty open set of points $x_*\in\mathcal X_{d_*}$, outside the closed set $\mathcal B_1$, at which seven simple real critical planes have distinct values $z$, and these seven values map the open set onto a set with interior in $\RR^7$. For each such $x_*$ choose good points $x_n\in\mathcal X_{d_n}\setminus\mathcal B$ with $x_n\to x_*$. By Lemma~\ref{leaf} they have competitors $x_n'$ with centered spectrum exactly $d_n'$. The strengths of $x_n$ stay in a compact subset of $(0,\infty)$ in absolute value, so as in Lemma~\ref{cross} we may pass to a limit $M_*'$ of the $x_n'$, a positive matrix with centered spectrum $d_*'$. The seven values $z$ of $x_*$ are limits of values for real critical planes of $x_n$. Each is a simple root of the polynomial of $x_n$, so it belongs to a real critical plane of $x_n'$. By compactness of the real Grassmannian, the seven values at $x_*$ are values at real critical planes of $M_*'$.

Let $\mathcal R$ be the set of classes of all matrices $M_*'$ that arise in this way, for the fixed $d_*'$. We claim that $\mathcal R$ is contained in a semialgebraic set of dimension at most $6$, and write $\dim\mathcal R\le6$ for this. Each matrix has finitely many real critical values, since a semialgebraic critical set has finitely many connected components and the height is constant on each. So the seven-tuples of critical values of matrices in $\mathcal R$ form a set of dimension at most $6$, and cannot fill an open set of $\RR^7$. This contradiction proves the proposition.

To prove the claim, describe $M_*'$ by its mean $m'$ and by the table $s'\in\mathbb{RP}^7$ in an eigenframe. Rotations inside eigenspaces do not change the class.

Suppose first that $d_*'$ has a single repeated pair $i,j$. The numbers $e_k$ of $x_n'$ are equal to those of $x_n$ and stay bounded, and $\operatorname{disc}x_n'\to0$. So all polynomials $N_k$ of Proposition~\ref{den} vanish at $M_*'$. But $N_2$ does not vanish identically in $(m',s')$. To see this take a Fano table and approach the matrix by diagonal matrices with simple spectrum. For these the $21$ critical values are the seven products $m_im_jm_k$ and the seven numbers \eqref{mixedz}, each of the latter taken twice. This holds at $M_0$, hence for general diagonal matrices, and then for all by continuity of the $N_k$. In the limit all values stay finite, except the two equal values for $a=i\oplus j$, which have a simple pole with nonzero coefficient, by the remark after \eqref{mixedz}. So $\operatorname{disc}(M)\,e_2$ has a nonzero limit. Since $(m',s')$ runs over a connected analytic manifold of dimension $8$, the equation $N_2=0$ defines a set of dimension at most $7$. The rotations in the plane of $i,j$ act on it with one-dimensional orbits. Indeed, if all these rotations fixed the table they would lie in $G_2$, and their common fixed space, of dimension five, would be closed under the product. That is impossible, since two orthogonal unit vectors $x,y$, the vector $x\times y$ and a unit vector orthogonal to these three generate $V$ under the product. So $\dim\mathcal R\le6$ in this case.

Suppose now that $d_*'$ has more repetitions. Then the group of rotations inside eigenspaces contains the rotations in two disjoint coordinate planes, or all rotations of a coordinate three-space. For some Fano table, two such infinitesimal rotations in planes with different index sums are independent modulo $\mathfrak g_2$, by Section~\ref{sec:setup}. So the orbits have dimension at least $2$ outside a set of tables of dimension at most $6$, and they have dimension at least $1$ everywhere, as we have just seen. Together with $m'$ this gives at most $1+\max(7-2,\,6-1)=6$ dimensions of classes.
\end{proof}

\subsection*{The count}
\begin{theorem}\label{count1024}
For every $x\in\mathcal X$ outside a semialgebraic set of dimension at most $13$, the set $\mathcal N(x)$ has $1024$ elements, and $F$ is constant on it.
\end{theorem}
\begin{proof}
Restrict to good points $x$ whose centered spectrum is in $\mathcal C_0$. This excludes a set of dimension at most $13$, and Corollary~\ref{constant} holds for these points with the same proof. Let $\mathcal B'$ be the union of $\mathcal B$ and of all $\mathcal X_d$ with $d$ in the closure of $E'$. Its dimension is at most $12$, because $4+8=12$. So $\mathcal X\setminus\mathcal B'$ is connected and the good points are dense in it. By Proposition~\ref{repeat} the hypothesis of Corollary~\ref{constant} holds at each of its points. Hence $|\mathcal N(x)|$ and $|F(\mathcal N(x))|$ are constant on the good points of $\mathcal X\setminus\mathcal B'$. Near $M_0$ there are such points to which Corollary~\ref{start} applies, and there the numbers are $1024$ and $1$.
\end{proof}

\begin{proof}[Proof of Theorems~\textup{\ref{main}} and~\textup{\ref{main2}}]
Let $x\in\mathcal X$ be as in Theorem~\ref{count1024} and good. By condition (3), every positive form with $21$ simple critical planes and the same strengths has an inverse metric with simple spectrum, so it is represented by points of $\mathcal X$, all in $\mathcal N(x)$. Conversely the points of $\mathcal N(x)$ are general, so they represent such forms. The group of $64$ sign changes acts freely on $\mathcal N(x)$, and its orbits are the equivalence classes. There are $1024/64=16$ of them. Since $F$ is constant on $\mathcal N(x)$, these forms have the same measurements as $x$. Conversely let $\omega_{M'}$ have $21$ simple critical planes and the same measurements as $x$. The measurements determine the eigenvalues, so $M'$ has simple spectrum and is represented by a point $x'\in\mathcal X$. Then $\Phi(x')=\Phi(x)$, because $\Phi$ is a function of $F$, and the strengths agree.

The positive forms excluded are those with a repeated eigenvalue of $M$ and those represented by an excluded set of dimension at most $13$ in $\mathcal X$. Each class has dimension at most $21$. So the excluded forms make up a semialgebraic set of dimension at most $34$ in the $35$-dimensional space $\Lambda^3V^*$. It is contained in the zero set of a nonzero polynomial.
\end{proof}

\subsection*{A related statement about curvature}
Miao, Qi and Wei study numbers that they call $M$-eigenvalues of a curvature tensor $R$. These are the $\lambda$ with $R_{ijkl}y^jx^ky^l=\lambda x_i$ for unit vectors $x,y$. They state \cite[Theorem~8]{MQW} that for a conformally flat metric in dimension $m$ whose Ricci tensor has $m$ independent eigenvectors, the curvature tensor at a point can be determined by $\binom m2$ of these values, which is $21$ for $m=7$. This concerns curvature tensors of that kind, not three-forms, and we do not use it. We have read only the arXiv version, not the journal article.

\section{The exact calculations}\label{sec:calc}

The programs are in the ancillary folder and are run together by \texttt{bash run.sh}. They need Python with NumPy, SymPy and python-flint and take less than a minute. All arithmetic is exact, over $\ZZ$, $\QQ$ or a prime field. The table lists what each one contributes.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Calculation & Program & Used for\\
\midrule
\ref{calc:eight} & \path{eighth_moment.py} & the moment $\mathcal P_4$ and $H$ at all shifts\\
\ref{calc:sec} & \path{section.py} & $F$ contracts no hypersurface\\
\ref{calc:den} & \path{denominators.py} & the denominator of the $e_j$\\
\ref{calc:rank} & \path{rank.py} & $\mathcal Q$ is an immersion off codimension two\\
\ref{calc:angular} & \path{factor.py} & irreducibility of the critical set\\
\ref{calc:seven} & \path{seven_readings.py} & seven independent readings\\
\ref{calc:tangent} & \path{tangent_identities.py}, \path{tangent_rank.py} & motions with fixed gaps\\
\ref{calc:control} & \path{control.py} & the explicit neighborhood\\
\bottomrule
\end{tabular}
\end{center}

A calculation modulo a prime is used only to show that an integer or a resultant is not zero, that a rank is at least a given number, that a polynomial has no factor of a certain kind, or that solutions are nonsingular. Each of these passes to characteristic zero, as explained where it is used. The identities in Calculations~\ref{calc:eight} and \ref{calc:tangent} are checked over $\QQ$ or $\ZZ$. The random choices in the programs are fixed by seeds.

\section*{Availability and use of AI}
\emph{Availability.} The programs are in the folder \path{papers/strengths/ancillary} of the author's own public repository
\begin{center}
\url{https://github.com/paglijoh-code/gap-algebras-three-forms}.
\end{center}

\emph{Use of AI.} The results were discovered with AI research tools directed by the author. The text of this paper and the programs were written mainly by AI tools. AI systems also searched the literature and checked the proofs. An AI referee that had not written the text read every proof and found no gap, and the changes it asked for were made. It wrote its own versions of the programs for Calculations~\ref{calc:sec} and~\ref{calc:rank}, with the same result. In four numerical tests it found exactly sixteen classes, and these share all $21$ values up to rounding. A second AI referee, who had not written the text either, read the manuscript from which the first version was made. It asked for additions to the proofs at several places and then checked them. Version~2 contains these additions. The theorems are unchanged.

\emph{Reading.} The author has read the abstract and the introduction, and relies on the exact computations and on checks by AI systems for the rest. No person has checked the proofs line by line. There has been no peer review by a journal.

\emph{Formal proof.} The theorems of this paper are not formalized.

\end{document}